\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,enumitem,etoolbox}
\usepackage[hidelinks]{hyperref}
\setlist[enumerate]{font=\upshape}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase}{}{}{}
\makeatother
\author[Y. Ishida and K. Takeuchi]{Contributed by Yawara Ishida and Kota Takeuchi}

\newcommand{\g}{\mathfrak{g}}
\newcommand{\gO}{\mathfrak{g}_{\Omega}}
\newcommand{\slt}{\mathfrak{sl}_2}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\tr}{tr}

\title[Simple Lie rings of finite Morley rank]{Simple Lie rings of finite Morley rank are finite-dimensional Lie algebras}
\date{Version 3, 4 January 2027}

\begin{document}

\begin{abstract}
We prove the `log CZ' conjecture of Deloro and Tindzogho Ntsiri, the analogue of the Cherlin--Zilber conjecture for Lie rings, in all characteristics. An infinite simple Lie ring of finite Morley rank is a simple Lie algebra of finite dimension over an algebraically closed field. The field is the centroid of the ring. It is interpretable without parameters in the pure Lie ring, whose Morley rank equals the dimension. If the characteristic exceeds the rank, the algebra is of Lie--Chevalley type. The proof of the main theorem does not use the theory of simple Lie algebras in positive characteristic. In prime characteristic it counts the degrees of gradings over an algebraic closure of the prime field to show that the centroid is infinite. Moreover, every infinite connected Lie ring of finite Morley rank has an infinite definable abelian subring, and every element of the Lie ring has an infinite centraliser.
\end{abstract}

\maketitle

\noindent\textbf{About this paper.} This paper is part of a project on open problems in model theory \cite{OpenProblems}. AI agents found its results and proofs and wrote most of the text. Other AI agents reviewed the proofs in two ways, independently of each other: one reconstructed them from the statements of the theorems and, where needed, of intermediate lemmas, and another tried to refute them. People were involved, but no human expert has checked the proofs, and there may be mistakes. Those who make this paper public do not claim to have discovered its results or proofs, and they claim no priority. Please keep this in mind when you cite it.

\section{Introduction}

\subsection{The question}

Start with a simple Lie algebra of finite dimension over an algebraically closed field, and forget the multiplication by scalars. What remains is an abelian group with a bracket. Can the field and its action be recovered from the addition and the bracket alone? And how can one recognise the Lie rings that arise in this way?

Here a \emph{Lie ring} is an abelian group with a biadditive bracket $[x,y]$ such that $[x,x]=0$ and
\[
 [x,[y,z]]=[[x,y],z]+[y,[x,z]]
\]
for all elements $x,y,z$. So it is a Lie algebra over $\ZZ$, and no field is given that acts on it. An \emph{ideal} is an additive subgroup $I$ with $[x,I]\subseteq I$ for all $x$. A Lie ring is \emph{simple} if its bracket is not zero and if zero and the whole ring are its only ideals. For every prime number $\ell$ the kernel and the image of the multiplication by $\ell$ are ideals. So the additive group of a simple Lie ring is a vector space over $\Fp$ for a prime $p$, or over $\QQ$, and one says that the ring has characteristic $p$ or characteristic $0$.

The answer to the first question is yes. The scalars need not be chosen: they can be read off from the Lie ring. The \emph{centroid} of a Lie ring $\g$ is the ring of all additive maps $f\colon\g\to\g$ such that $f([x,y])=[x,f(y)]$ for all $x,y\in\g$. If $\g$ comes from an algebra as above, then its centroid is the given field with its action on $\g$ (Remark~\ref{rem:converse}).

This paper is about the second question. There are many other infinite simple Lie rings, for example $\slt(\QQ)$. So one looks for a condition that singles out those that come from algebras over algebraically closed fields. Model theory offers such a condition, which says that there is a good notion of dimension. A subset of a structure, or of one of its finite powers, is \emph{definable} if it is described by a first-order formula with parameters from the structure. \emph{Morley rank} is a dimension for definable sets. Finite nonempty sets have rank $0$, and a definable set has rank at least $n+1$ if it contains infinitely many disjoint definable subsets of rank at least $n$. (To be precise, one looks for these subsets in a sufficiently large elementary extension of the structure.) In an algebraically closed field the definable sets are the constructible sets, and the Morley rank is the dimension of algebraic geometry. A structure has finite Morley rank if the ranks of its definable sets are finite numbers. A Lie algebra of finite dimension over an algebraically closed field is definable in this field, and therefore it has finite Morley rank as a Lie ring. Conversely, is every infinite simple Lie ring of finite Morley rank a simple Lie algebra of finite dimension over an algebraically closed field?

The corresponding question for groups is the Cherlin--Zilber conjecture. It says that every infinite simple group of finite Morley rank is an algebraic group over an algebraically closed field, and it is open \cite[Section~1]{Tent}. Deloro and Tindzogho Ntsiri formulated the analogue for Lie rings and called it `log CZ'. They find it implicit in the thesis of Rosengarten.

\begin{conjecture}[{\cite[Section~1.2]{DT}}]\label{conj:logcz}
Let $\g$ be an infinite simple Lie ring of finite Morley rank. Suppose that the characteristic is sufficiently large. Then $\g$ is a simple Lie algebra over an algebraically closed field.
\end{conjecture}

Deloro and Tindzogho Ntsiri consider several meanings of `sufficiently large': characteristic $0$; a prime $p>f(d)$ for some function $f$, where $d$ is the Morley rank of $\g$; a prime $p>d$, where the conclusion also says that $\g$ is of Lie--Chevalley type (see Corollary~\ref{cor:type} below); and, in the most optimistic version, a prime $p>3$. They do not believe in a general passage from groups of finite Morley rank to Lie rings, or back. So the conjecture on Lie rings is a question of its own. Is a good notion of dimension enough to force a field of scalars upon a simple Lie ring?

\subsection{Results}

The following theorem answers the second question. By the \emph{pure} Lie ring $\g$ we mean $\g$ as a structure that has only its addition and its bracket.

\begin{theorem}\label{thm:main}
Let $\g$ be an infinite simple Lie ring of finite Morley rank, of any characteristic, and let $K$ be its centroid.
\begin{enumerate}[label=(\roman*)]
\item The ring $K$ is an algebraically closed field, and $\g$ is a simple Lie algebra of finite dimension over $K$.
\item\label{it:mainint} The field $K$ and its action on $\g$ are interpretable without parameters in the pure Lie ring $\g$, and the dimension of $\g$ over $K$ is the Morley rank of the pure Lie ring $\g$.
\end{enumerate}
\end{theorem}

In characteristic $0$ the conjecture was known. In prime characteristic, results of Myasnikov and Sohrabi \cite{MS} leave one possibility to exclude. Could the centroid of an infinite simple Lie ring of finite Morley rank be finite? We show that it cannot, for every prime, including $2$ and $3$. The proof of Theorem~\ref{thm:main} does not use the classification of the simple Lie algebras in positive characteristic. Among the theorems and corollaries of this paper, only Corollary~\ref{cor:type}, which determines the type of the algebra, depends on it. Section~\ref{sec:known} says more about the known results.

In part~\ref{it:mainint}, interpretable means the following. The elements of $K$ are represented by finite tuples of elements of $\g$, and there are formulas that say which tuples represent a scalar, when two of them represent the same scalar, and how the scalars are added, multiplied and applied to $\g$. For a given rank of the pure Lie ring the same formulas can be used for all such rings (Remark~\ref{rem:uniform}). The theorem also holds if $\g$ is definable in a structure of finite Morley rank with more relations and functions than those of the Lie ring. In such a structure the rank of $\g$ is at least its rank as a pure Lie ring, that is, the dimension of $\g$ over $K$, and it can be larger. In Corollaries~\ref{cor:type} and~\ref{cor:small} below, $d$ may be the rank of $\g$ in such a structure.

The converse of the theorem holds as well (Remark~\ref{rem:converse}). So the infinite simple Lie rings of finite Morley rank are exactly the Lie rings that come from the simple Lie algebras of finite dimension over algebraically closed fields. Moreover, every isomorphism $u$ between two of these rings induces an isomorphism $\sigma$ between their fields, and $u$ is semilinear with respect to $\sigma$ (Corollary~\ref{cor:iso}\ref{it:semi}). So to classify these Lie rings up to isomorphism is the same as to classify these Lie algebras up to semilinear isomorphism.

If the characteristic is greater than the rank, we can say more. A Lie algebra over $K$ is of \emph{Lie--Chevalley type} if it is obtained from a Chevalley basis of a simple complex Lie algebra by extension of scalars from $\ZZ$ to $K$.

\begin{corollary}\label{cor:type}
Let $\g$ be an infinite simple Lie ring of finite Morley rank $d$ and prime characteristic $p>d$. Then $\g$ is of Lie--Chevalley type over its centroid, and its Killing form is nondegenerate.
\end{corollary}

Theorem~\ref{thm:main} and Corollary~\ref{cor:type} prove all versions of Conjecture~\ref{conj:logcz}. In characteristics $2$ and $3$ the assumption of the corollary is never satisfied, since $d\ge\dim_K\g\ge3$. The corollary is false for $p=d>3$, as the Witt algebra of dimension $p$ shows (Example~\ref{ex:witt}).

The next two theorems are about Lie rings that need not be simple. A definable group is \emph{connected} if it has no proper definable subgroup of finite index, and a Lie ring is connected if its additive group is.

\begin{theorem}\label{thm:abelian}
Every infinite Lie ring of finite Morley rank has an infinite connected definable abelian subring.
\end{theorem}

\begin{theorem}\label{thm:centr}
Let $G\ne0$ be a connected Lie ring of finite Morley rank. Then the centraliser of every element of $G$ is infinite.
\end{theorem}

For characteristics different from $2$ and $3$, Theorem~\ref{thm:abelian} is a theorem of Rosengarten, whose proof relies on results in the finite case \cite[Fact~1]{DT}. Deloro and Tindzogho Ntsiri note that the case of characteristic $3$ is open, and they ask for a proof that does not use the classification of the simple Lie algebras in positive characteristic \cite[Questions~1 and~9]{DT}. The proof in Section~\ref{sec:abelian} works in all characteristics and uses only the rank. Theorem~\ref{thm:centr} answers the second part of \cite[Question~9]{DT}. The corresponding theorem on groups is due to Borovik, Burdges and Cherlin \cite[Proposition~1.1]{BBC}. The third part of \cite[Question~9]{DT} is discussed in Remark~\ref{rem:component}.

\begin{corollary}\label{cor:small}
Let $\g$ be an infinite simple Lie ring of finite Morley rank $d\le4$, and let $K$ be its centroid. Then $d=3$. If the characteristic is not $2$, then $\g$ is isomorphic to $\slt(K)$. If it is $2$, then $\g$ has a basis $e,f,h$ over $K$ with $[e,f]=h$, $[h,e]=e$ and $[h,f]=f$. In particular, there is no simple Lie ring of Morley rank $4$ in any characteristic.
\end{corollary}

For characteristics different from $2$ and $3$ this was known, by Rosengarten for $d\le3$ and by Deloro and Tindzogho Ntsiri for $d=4$ (Section~\ref{sec:known}). They ask what happens in characteristic $3$ \cite[Question~1]{DT}. By Theorem~\ref{thm:abelian} and Corollary~\ref{cor:small}, Rosengarten's theorem on abelian subrings and the results on simple Lie rings of rank at most $4$ hold there as well. In characteristic $2$ the Lie algebra $\slt(K)$ is not simple, and the algebra in the corollary takes its place.

Finally, we describe all isomorphisms between infinite simple Lie rings of finite Morley rank. We also show that an uncountable one of these rings is determined up to isomorphism by its first-order theory and its cardinality.

\begin{corollary}\label{cor:iso}
Let $\g$ be an infinite simple Lie ring of finite Morley rank with centroid $K$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:semi} Let $\g'$ be another such ring, with centroid $K'$. For every isomorphism $u\colon\g\to\g'$ of Lie rings there is exactly one isomorphism $\sigma\colon K\to K'$ of fields such that $u(cx)=\sigma(c)u(x)$ for all $c\in K$ and $x\in\g$.
\item\label{it:cat} The theory of the pure Lie ring $\g$ is categorical in every uncountable cardinal, that is, any two of its models of the same uncountable cardinality are isomorphic.
\end{enumerate}
\end{corollary}

Once Theorem~\ref{thm:main} is known, part~\ref{it:cat} also follows from Myasnikov's description of the models of the complete theory of an algebra of finite dimension over a field \cite{MyS}, see \cite[Theorem~4.14]{MS}. We give a direct proof.

\subsection{Known results}\label{sec:known}

In characteristic $0$ Zilber announced the result in 1982, and Deloro and Tindzogho Ntsiri give a proof \cite[Section~3.0 and Theorem~0(iii)]{DT}. The integers act on $\g$ and commute with all adjoint maps, and from this one obtains an infinite definable field. The conjecture in characteristic $0$ is also a special case of a theorem of Myasnikov and Sohrabi on rings that need not be associative. They show that a ring with a torsion-free additive group has finite Morley rank if and only if it is a finite direct sum of algebras of finite dimension over algebraically closed fields of characteristic $0$ and of an algebra over $\QQ$ with zero multiplication \cite[Theorem~1.2]{MS}.

Myasnikov and Sohrabi define the \emph{largest ring of scalars} of a ring in \cite[Section~4.1]{MS}. For a simple Lie ring $\g$ it is the centroid, the largest commutative subring of $\operatorname{End}(\g,+)$ over which the bracket is bilinear. That a ring of finite Morley rank interprets its largest ring of scalars goes back to Myasnikov \cite{MyD,MyT}, see \cite[Section~3.1 and Lemma~3.6]{MS}. In prime characteristic their results leave two cases. Either the centroid is an algebraically closed field over which $\g$ has finite dimension, or it is finite \cite[Propositions~4.9 and~4.13]{MS}. So the question is whether the centroid can be finite.

For simple rings that are not Lie rings this happens. Take an algebraically closed field $F$ of characteristic $p$ and replace its product by $x*y=x^py^p$. We obtain a ring of Morley rank $1$, and it is simple, since $a*F=F$ for every $a\ne0$. If an additive map $f\colon F\to F$ satisfies $f(x*y)=f(x)*y=x*f(y)$ for all $x,y\in F$, then $f(1*y)=f(1)^py^p=f(y)^p$. Hence $f(y)=f(1)y$ for all $y$, and $f(1)=f(1)^p$. So the centroid has only $p$ elements. A proof of the conjecture in prime characteristic therefore has to use that $\g$ is a Lie ring and not just any simple ring.

Nesin studied rings of finite Morley rank that need not be associative, and showed that a connected soluble Lie ring of finite Morley rank interprets an algebraically closed field if it is not nilpotent \cite[Section~4]{Nes}. For characteristic $p>3$ the known results on simple Lie rings concern small ranks. The thesis of Rosengarten (1991), which was directed by Cherlin, treats the ranks up to $3$. Connected Lie rings of rank $1$ are abelian, those of rank $2$ are soluble, and the simple ones of rank $3$ are the algebras $\slt(K)$ \cite[Sections~1.2 and~3]{DT}. Deloro and Tindzogho Ntsiri showed that rank $4$ is impossible \cite[Theorem~4]{DT}. They also proved an analogue of Lie's theorem for soluble Lie rings whose characteristic exceeds the rank \cite[Theorem~A and Corollary~A2]{DTS}, and Tindzogho Ntsiri and Zamour studied Cartan subrings of soluble Lie rings \cite{TZ}. Zamour began a theory of restricted Lie algebras of finite Morley rank, with a decomposition into weight spaces for certain tori \cite[Theorem~1.2]{Zamour}. Invitti extended many of these results to a wider class of Lie rings, those of finite dimension in the sense of Wagner, and proved a version of the conjecture for them in characteristic $0$ \cite{Invitti}.

The simple Lie algebras of finite dimension over an algebraically closed field of characteristic $p>3$ have been classified by Block, Wilson, Premet and Strade \cite{PS,PSVI}. We use this classification only for Corollary~\ref{cor:type} and, through a theorem of Bois \cite{Bois}, in one sentence of Remark~\ref{rem:uniform}.

\subsection{The idea of the proof}

Fields are easy to find on small pieces of $\g$. If a connected abelian Lie ring acts nontrivially on an abelian group that has no proper infinite definable invariant subgroup, then the maps by which it acts generate a field. This is Zilber's form of Schur's lemma \cite[Sections~1.1 and~2.4]{Del}. The difficulty is that different pieces can have different fields. And even if the field is the same, the bracket need not be bilinear over it. Consider $\slt(K)$ with its usual basis $e,h,f$, where $K$ is an algebraically closed field of characteristic $p\ne2$, and write the elements as $x^pe+yh+zf$. In the coordinates $x$, $y$ and $z$ each of the three lines is a vector space over $K$, and the maps $\ad(bh)$ with $b\in K$ act on each line by scalars. But the bracket takes the coordinates $x$ and $z$ to $x^pz$, which is not bilinear. If one sees only the lines and the maps $\ad(bh)$, then nothing tells us which coordinates are the right ones.

So we do not try to fit the fields together. We look at the centroid instead, as Myasnikov and Sohrabi do. By Schur's lemma it is a field, and it is interpretable in $\g$. If it is infinite, then Theorem~\ref{thm:main} follows quickly (Section~\ref{sec:centroid}). In characteristic $0$ it contains $\QQ$. Up to this point we follow their idea. In prime characteristic $p$ it remains to show that \emph{the centroid is not finite}.

We do this by counting. Suppose that the centroid has $p^c$ elements, and let $\Omega$ be an algebraic closure of $\Fp$. Then the Lie algebra $\Omega\otimes_{\Fp}\g$ over $\Omega$ is the direct sum of $c$ simple ideals, and this number is fixed. On the other hand, the algebra has gradings. A grading splits an algebra into components that are labelled by degrees, and the bracket adds the degrees. We construct a sequence of gradings of this algebra with more and more nonzero degrees. Yet the ideal that is generated by the component of one nonzero degree is small: it involves only a bounded number of degrees, with the same bound for all gradings of the sequence. Now every ideal is the sum of some of the $c$ simple ideals. For each simple ideal that is contained in a small ideal, choose one such small ideal. Then the sum of the at most $c$ chosen ideals contains all small ideals, and hence the components of all nonzero degrees. But it involves only a bounded number of degrees. This is a contradiction.

The gradings come from derivations, and here we use that $\g$ is a Lie ring: the adjoint maps are derivations, and so are their $p$-th powers. We construct an infinite connected group $A$ of commuting derivations of $\g$ that is mapped onto itself by $a\mapsto a^p$ and that acts by scalars on the quotients of a finite series of $\g$ (Section~\ref{sec:der}). The construction uses Theorem~\ref{thm:abelian} in the form of Theorem~\ref{thm:minimal}. In the example, the maps $\ad(bh)$ form such a group (see also Example~\ref{ex:sl2}). For each quotient on which $A$ acts nontrivially, let $\alpha_i(a)$ be the scalar by which $a\in A$ acts on it, where $i$ is the number of the quotient. For different $i$ these scalars may lie in different fields. But if $a^{p^n}=a$, then each of them is a zero of $X^{p^n}-X$, so that all of them can be compared in one finite field, the subfield of $\Omega$ with $p^n$ elements. For every $n\ge1$ the derivations $a\in A$ with $a^{p^n}=a$ are diagonalisable on $\Omega\otimes_{\Fp}\g$, and they give a grading. Its degrees are the maps $\varphi^r\alpha_i$ with $0\le r<n$ and possibly the zero map, where $\varphi$ is the Frobenius map $x\mapsto x^p$ and $\alpha_i$ is restricted to these derivations. The powers of $\varphi$ appear because the tensor product is taken over $\Fp$, so that with an eigenvalue all its conjugates occur.

We let $n$ run through the numbers $Np^k$ with a suitable fixed $N$. For these $n$ and each fixed $i$, the maps $\varphi^{Nj}\alpha_i$ with $0\le j<p^k$ are linearly independent over $\Fp$ (Lemma~\ref{lem:indep}). So there are at least $p^k$ nonzero degrees, and their number tends to infinity with $k$. It remains to see why the ideals are small. Two homogeneous elements of degrees $\varphi^r\alpha_i$ and $\varphi^s\alpha_j$ commute unless the sum of the degrees is $0$ or again of the form $\varphi^t\alpha_l$. The main point is that the equation
\[
 \varphi^r\alpha_i+\varphi^s\alpha_j=\varphi^t\alpha_l
\]
has, for given $r$, $i$, $j$ and $l$, only a bounded number of solutions $(s,t)$ with $0\le s,t<n$, and that the bound does not depend on $k$ (Lemma~\ref{lem:few}). So a homogeneous element of nonzero degree commutes with the components of all but a bounded number of degrees. Now consider the ideal that the elements of a given nonzero degree generate. It is spanned by iterated brackets that start from such an element. They can be long, and each additional homogeneous factor adds its degree. By the Jacobi identity we need only additional factors of degree $0$ or of one of the few exceptional degrees for the starting component. If all of them have degree $0$, then the degree does not change. Otherwise take the outermost additional factor of nonzero degree. By the same bound, the bracket to which it is applied can have only a bounded number of degrees if the result is not zero, however long this bracket is. So the ideal involves only a bounded number of degrees (Lemma~\ref{lem:ideal}).

\subsection{The parts of the paper}

The following table shows how the parts depend on each other.

\medskip
\begin{center}
\begin{tabular}{lll}
Section & Content & Uses \\
\hline
\ref{sec:rank} & facts on rank and connected groups & \\
\ref{sec:abelian} & Theorem~\ref{thm:abelian}, by way of Theorem~\ref{thm:minimal} & Section~\ref{sec:rank} \\
\ref{sec:centroid} & the centroid, characteristic $0$ & Section~\ref{sec:rank} \\
\ref{sec:der} & the group $A$ & Section~\ref{sec:rank}, Theorem~\ref{thm:minimal} \\
\ref{sec:finite} & the equation between degrees & Sections~\ref{sec:rank} and~\ref{sec:der} \\
\ref{sec:count} & Theorem~\ref{thm:main} & Sections~\ref{sec:centroid}, \ref{sec:der} and~\ref{sec:finite} \\
\ref{sec:conseq} & Theorem~\ref{thm:centr}, & Theorem~\ref{thm:main}, \\
 & Corollaries~\ref{cor:small} and~\ref{cor:iso} & Sections~\ref{sec:rank}, \ref{sec:abelian} and~\ref{sec:centroid} \\
\ref{sec:type} & Corollary~\ref{cor:type} & Theorem~\ref{thm:main}, \\
 & & Sections~\ref{sec:centroid} and~\ref{sec:conseq}, \\
 & & classification \\
\hline
\end{tabular}
\end{center}
\medskip

The proof of Theorem~\ref{thm:main} has two main prerequisites. One is the elementary theory of groups of finite Morley rank, which Section~\ref{sec:rank} summarises and which contains Macintyre's theorem that an infinite field of finite Morley rank is algebraically closed. The other is Jacobson's density theorem for simple modules. No deep theorem on simple Lie algebras is needed.

\subsection{Open questions}

Theorem~\ref{thm:main} reduces the study of the infinite simple Lie rings of finite Morley rank to a question of algebra, the classification of the simple Lie algebras of finite dimension over algebraically closed fields. In characteristics $2$ and $3$ this question remains. Premet and Strade called it wide open in 2006 \cite[Section~6]{PS}. For characteristic $2$ a classification has been proposed by Shao and Zhao \cite{SZ}. Deloro and Tindzogho Ntsiri also ask whether work on the conjecture could give a blueprint for the classification in characteristic $p>3$ \cite[Section~1.2]{DT}. Our proof does not do this. It finds the field without looking at the structure of the algebra.

Invitti has formulated a version of the conjecture for Lie rings in finite-dimensional theories and notes that it is open in positive characteristic, already in dimension $3$ \cite[Introduction]{Invitti}. These theories include, for instance, those of real closed and of pseudofinite fields. Our proof uses throughout that descending chains of definable subgroups become constant, that definable groups have connected components, and that infinite definable fields are algebraically closed. None of this holds in general there.

\section{Rank and connectedness}\label{sec:rank}

This section collects the facts on finite Morley rank that we use. All of them are standard. They are stated for groups of finite Morley rank, with references to the textbooks, in \cite[Sections~1.2 and~2.2]{DT}. A group that is definable in a larger structure of finite Morley rank becomes such a group with the structure that is induced on it.

We work in a structure of finite Morley rank. As usual, \emph{definable} means definable with parameters, and the quotient of a definable set by a definable equivalence relation also counts as a definable set. Every nonempty definable set $X$ has a rank $\rk X$, which is a natural number, and $\rk X=0$ holds exactly when $X$ is finite. All groups in this section are abelian and written additively. If $H$ is a definable subgroup of a definable group $G$, then
\[
 \rk G=\rk H+\rk(G/H).
\]
So $H$ has finite index in $G$ if and only if $\rk H=\rk G$. Every descending chain of definable subgroups becomes constant. Hence $G$ has a smallest definable subgroup $G^\circ$ of finite index, its \emph{connected component}. A \emph{connected} group is a definable group $G$ with $G=G^\circ$. The following rules will be used all the time.

\begin{enumerate}[label=(R\arabic*)]
\item\label{it:same} Let $G$ be connected. A definable subgroup of $G$ that has the rank of $G$ is equal to $G$. The image of $G$ under a definable homomorphism is connected. In particular, a definable homomorphism from $G$ to a finite group is zero.
\item\label{it:onto} Let $f\colon G\to G$ be a definable endomorphism of a connected group. If the kernel of $f$ is finite, then $f(G)=G$, since $f(G)$ has the rank of $G$. Conversely, if $f(G)=G$, then the kernel of $f$ is finite.
\item\label{it:sum} The sum of a family of connected subgroups of a definable group is connected, and it is the sum of finitely many members of the family. To see this, take a sum $S$ of finitely many members whose rank is as large as possible. For every member $H$ the group $S+H$ is connected and has the rank of $S$, so that $H\subseteq S$.
\item\label{it:ext} If $H$ is a connected subgroup of a definable group $G$ and $G/H$ is connected, then $G$ is connected. Indeed $H\subseteq G^\circ$, and $G^\circ/H$ has finite index in $G/H$.
\end{enumerate}

In~\ref{it:sum} nothing is assumed about how the members of the family depend on each other. So the rule also applies to families that are not definable.

By a \emph{definable group $A$ of endomorphisms} of a definable group $V$ we mean a definable group $A$ with an injective homomorphism into $(\operatorname{End}(V),+)$ such that the map $A\times V\to V$, $(a,v)\mapsto a(v)$, is definable.

\begin{lemma}\label{lem:field}
Let $F$ be an infinite definable field. Then $F$ is algebraically closed, every infinite definable subring of $F$ is equal to $F$, and every definable vector space $V$ over $F$ has finite dimension, at most $\rk V$.
\end{lemma}

\begin{proof}
The first assertion is Macintyre's theorem \cite[Section~2.2]{DT}. For the second one let $U$ be an infinite definable subring and $0\ne a\in U$. The descending chain of the groups $a^iU$ becomes constant, and we may cancel $a$, so that $aU=U$. Hence $1\in U$ and $a^{-1}\in U$. So $U$ is an infinite definable field and therefore algebraically closed. If $x_1,\ldots,x_j\in F$ are linearly independent over $U$, then $U^j$ embeds definably into $F$, and $j\le j\rk U\le\rk F$. So $F$ has finite degree over $U$, and $F=U$ because $U$ is algebraically closed. The same count with $F$ and $V$ in place of $U$ and $F$ gives the last assertion.
\end{proof}

Now let $G$ be a definable Lie ring. We call $G$ connected if its additive group is connected, and a connected subring or ideal is always a definable one. For $x\in G$ let $\ad x$ be the map $y\mapsto[x,y]$. Its kernel is the centraliser $C_G(x)$, and the intersection of all centralisers is the centre $Z(G)$. For subsets $U,V$ of $G$ we write $[U,V]$ for the additive subgroup that is generated by all $[u,v]$ with $u\in U$ and $v\in V$. If $U$ or $V$ is a connected subgroup, then $[U,V]$ is connected by~\ref{it:sum}, because it is a sum of images of this subgroup. If $I$ is a definable ideal of $G$, then so is $I^\circ$, since $\ad x$ maps $I^\circ$ onto a connected subgroup of $I$. In the same way one sees that the component $H^\circ$ of a definable subring $H$ is an ideal of $H$. In particular, an infinite simple Lie ring of finite Morley rank is connected.

The lower central series of $G$ is given by $\gamma_1(G)=G$ and $\gamma_{j+1}(G)=[G,\gamma_j(G)]$. Its members are ideals, and they are connected if $G$ is. The ring $G$ is \emph{nilpotent} if $\gamma_{j+1}(G)=0$ for some $j$, and the least such $j$ is its class.

A \emph{derivation} of a Lie ring $G$ is an additive map $\delta\colon G\to G$ with $\delta([x,y])=[\delta(x),y]+[x,\delta(y)]$. By the Jacobi identity every $\ad x$ is a derivation, and
\begin{equation}\label{eq:der}
 \delta\circ\ad x-\ad x\circ\delta=\ad\delta(x)
\end{equation}
for every derivation $\delta$. In characteristic $p$ we use two consequences of the binomial formula. Let $q$ be a power of the prime $p$.

\begin{enumerate}[label=(P\arabic*)]
\item\label{it:derq} If $\delta$ is a derivation of a Lie ring of characteristic $p$, then so is $\delta^q$. Indeed, in the Leibniz formula for $\delta^q([x,y])$ all binomial coefficients but the first and the last one are divisible by $p$.
\item\label{it:comm} In an associative ring of characteristic $p$ let $\ad a$ be the map $b\mapsto ab-ba$. Then $a^qb-ba^q=(\ad a)^q(b)$, since $\ad a$ is the difference of two commuting maps, the left and the right multiplication by $a$.
\end{enumerate}

\section{Infinite abelian subrings}\label{sec:abelian}

In this section we prove Theorem~\ref{thm:abelian}. Nothing is assumed about the characteristic. The theorem follows from a statement about connected Lie rings in which every proper definable subring is finite, and it is this statement that we need later.

\begin{theorem}\label{thm:minimal}
Let $H$ be an infinite connected Lie ring of finite Morley rank. If all proper definable subrings of $H$ are finite, then $H$ is abelian.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:abelian} from Theorem~\ref{thm:minimal}]
Let $G$ be an infinite Lie ring of finite Morley rank. Among its infinite definable subrings choose one of least rank, and let $H$ be the connected component of this subring. Then $H$ is an infinite connected subring. An infinite definable subring of $H$ has at least the rank of $H$ by the choice of $H$, so it is equal to $H$ by~\ref{it:same}. Hence $H$ is abelian by Theorem~\ref{thm:minimal}.
\end{proof}

The idea for Theorem~\ref{thm:minimal} is this. The kernel of a derivation is a subring. So in a minimal counterexample every definable derivation that is not zero has a finite kernel and is therefore surjective. We enlarge the group of inner derivations $\ad x$ by their $p$-th powers, and we show that nothing has been added. Then all maps $(\ad x)^{p^j}$ are inner. They kill $x$, and only finitely many inner derivations do. So two of them are equal, and this contradicts the surjectivity of $\ad x$. The following lemma is used to show that nothing has been added.

\begin{lemma}\label{lem:injective}
Let $V$ be a connected abelian group, and let $A$ be a connected definable group of endomorphisms of $V$ that commute with each other. Then every $\delta\in A$ whose kernel is finite is injective.
\end{lemma}

\begin{proof}
By~\ref{it:onto} the map $\delta$ is surjective. So it maps $E=\ker\delta^2$ onto $\ker\delta$, and $E$ is finite. Every $\varepsilon\in A$ commutes with $\delta$ and maps $E$ into itself. For a fixed $v\in E$ the map $A\to E$, $\varepsilon\mapsto\varepsilon(v)$, is a definable homomorphism from a connected group to a finite one, hence zero. In particular $\delta(v)=0$. Thus $\ker\delta=\delta(E)=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimal}]
Suppose that $H$ is not abelian. We are going to derive a contradiction.

\textit{Step 1. There is a prime number $p$ with $pH=0$.} For every prime $p$ the group $pH$ is a connected ideal of $H$. Hence it is zero or equal to $H$. Suppose that $pH=H$ for all primes $p$. Then $nH=H$ for all integers $n\ge1$. If $nt=0$ for some $t\in H$ and $n\ge1$, then $[t,H]=[t,nH]=[nt,H]=0$. So all elements of finite order are central. Take an element $x$ that is not central. Its centraliser is a proper definable subring, hence finite, and it contains all multiples of $x$. So $x$ has finite order, which is a contradiction.

\textit{Step 2. Passage to a ring with centre zero.} The centre $Z(H)$ is a proper definable subring, hence finite. Put $G=H/Z(H)$. If $[x,H]\subseteq Z(H)$ for some $x\in H$, then the group $[x,H]$ is connected and finite, hence zero, and $x$ is central. This shows that $Z(G)=0$. The ring $G$ is infinite and connected, it has characteristic $p$, and its proper definable subrings are finite. Let $\delta\ne0$ be a definable derivation of $G$. Its kernel is a proper definable subring. So the kernel is finite, and $\delta$ is surjective by~\ref{it:onto}. In particular, for $0\ne x\in G$ the map $\ad x$ is surjective and the centraliser $C_G(x)$ is finite.

\textit{Step 3. A group of derivations.} Let $\ad G$ be the group of all maps $\ad x$ with $x\in G$, and put
\[
 D=\{(\ad x)^p+\ad y:x,y\in G\}.
\]
The elements of $D$ are definable derivations by~\ref{it:derq}. We need Jacobson's formula. It says that in an associative ring of characteristic $p$
\begin{equation}\label{eq:jac}
 (a+b)^p=a^p+b^p+\Lambda_p(a,b),
\end{equation}
where $\Lambda_p(a,b)$ is a sum of iterated commutators of $a$ and $b$. To prove it, write $(ta+b)^p=t^pa^p+b^p+\sum_{i=1}^{p-1}t^is_i$ with a variable $t$ and differentiate with respect to $t$. The left-hand side gives $\sum_{j=0}^{p-1}(ta+b)^ja(ta+b)^{p-1-j}$, which is equal to $(\ad(ta+b))^{p-1}(a)$ in characteristic $p$. So every $is_i$ is a sum of iterated commutators, and $i$ is invertible modulo $p$.

By~\eqref{eq:jac} we have $(\ad x+\ad x')^p=(\ad x)^p+(\ad x')^p+\ad z$ for some $z\in G$. Hence $D$ is a group, and $x\mapsto(\ad x)^p+\ad G$ is a homomorphism from $G$ onto $D/\ad G$. So $D/\ad G$ is connected. It is zero or infinite. Moreover,
\begin{equation}\label{eq:commD}
 \delta\varepsilon-\varepsilon\delta\in\ad G\qquad\text{for all }\delta,\varepsilon\in D.
\end{equation}
If $\delta$ or $\varepsilon$ is inner, this is~\eqref{eq:der}. For $\delta=(\ad x)^p$ the commutator with $\varepsilon$ arises from $\varepsilon$ when one takes the commutator with $\ad x$ on the left $p$ times, by~\ref{it:comm}. The first of these steps leads into $\ad G$ by~\eqref{eq:der}, and the other ones do not leave it.

\textit{Step 4. We have $D=\ad G$.} Suppose not. Then $D/\ad G$ is infinite, so that $\rk D>\rk(\ad G)$. Since $Z(G)=0$, the groups $\ad G$ and $G$ are isomorphic, and $\rk D>\rk G$. Fix an element $x\ne0$ of $G$. The homomorphism $D\to G$, $\delta\mapsto\delta(x)$, has a kernel $D_x$ of rank at least $\rk D-\rk G>0$. So the group $A=D_x^\circ$ is infinite. Let $\delta,\varepsilon\in A$. By~\eqref{eq:commD} the commutator of $\delta$ and $\varepsilon$ is $\ad z$ for some $z\in G$. Since $\delta$ and $\varepsilon$ kill $x$, we have $[z,x]=0$. So the commutator lies in the finite set $\ad C_G(x)$. For fixed $\varepsilon$ it depends additively and definably on $\delta\in A$, and $A$ is connected. So it is zero, and the elements of $A$ commute with each other. Now take $0\ne\delta\in A$. Its kernel is finite by Step~2. By Lemma~\ref{lem:injective} it is zero. But $\delta(x)=0$ and $x\ne0$. This is a contradiction.

\textit{Step 5. The end.} Let $0\ne x\in G$ and $T=\ad x$. By Step~4 the $p$-th power of an inner derivation is inner. So for every $j\ge0$ there is an element $x_j\in G$ with $T^{p^j}=\ad x_j$. Since $[x_j,x]=T^{p^j}(x)=0$, all $x_j$ lie in the finite set $C_G(x)$. Hence $T^{p^i}=T^{p^j}$ for some $i<j$. As $T$ is surjective, it follows that $T^{p^j-p^i}$ is the identity. So $T$ is injective. But $T(x)=[x,x]=0$. This contradiction proves the theorem.
\end{proof}

\section{The centroid}\label{sec:centroid}

Let $\g$ be a simple Lie ring. Its \emph{centroid} is the ring $K$ of all additive maps $f\colon\g\to\g$ such that $f([x,y])=[x,f(y)]$ for all $x,y\in\g$. No definability is required of $f$. We show that Theorem~\ref{thm:main} holds as soon as $K$ is infinite. This settles characteristic $0$. For characteristic $p$ we describe what happens if $K$ is finite. This is what Section~\ref{sec:count} is going to contradict.

Since $\g$ is simple and not abelian, we have $[\g,\g]=\g$ and $Z(\g)=0$. By skew symmetry every $f\in K$ satisfies
\begin{equation}\label{eq:cent}
 f([x,y])=[f(x),y]=[x,f(y)]\qquad(x,y\in\g).
\end{equation}

\begin{lemma}\label{lem:schur}
The centroid $K$ of a simple Lie ring $\g$ is a field, and $\g$ is a simple Lie algebra over $K$.
\end{lemma}

\begin{proof}
For $0\ne f\in K$ the kernel and the image of $f$ are ideals of $\g$ by~\eqref{eq:cent}. So $f$ is bijective, and its inverse belongs to $K$. For $f,f'\in K$ and $x,y\in\g$ we have $ff'([x,y])=f([x,f'(y)])=[f(x),f'(y)]$ and $f'f([x,y])=f'([f(x),y])=[f(x),f'(y)]$. Since $[\g,\g]=\g$, this gives $ff'=f'f$. The bracket is $K$-bilinear by~\eqref{eq:cent}, and an ideal of the algebra is an ideal of the ring.
\end{proof}

\subsection{An infinite centroid}

A structure is \emph{interpretable} in another one if its elements are the classes of a definable equivalence relation on a definable set, and if its relations and functions are definable on these classes. It is interpretable without parameters if all formulas can be chosen without parameters. By the \emph{pure} Lie ring $\g$ we mean the set $\g$ with its addition and its bracket, and with no further structure. If $\g$ is definable in a structure of finite Morley rank, then the pure Lie ring also has finite Morley rank, and this rank is at most the rank of $\g$ in the given structure, because fewer sets are definable, also in elementary extensions.

Apart from the equality of the dimension and the Morley rank, the following proposition is known. In part~\ref{it:interp} the centroid is the largest ring of scalars of the bracket. That it is interpretable goes back to Myasnikov \cite{MyD,MyT}, see \cite[Lemmas~3.6 and~4.6 and the proof of Proposition~4.9]{MS}. That an infinite centroid is algebraically closed, and that the dimension is then finite, is contained in \cite[Theorem~1.2 and Propositions~4.9 and~4.13]{MS}. In our case there is a short proof.

\begin{proposition}\label{prop:centroid}
Let $\g$ be an infinite simple Lie ring of finite Morley rank, and let $K$ be its centroid.
\begin{enumerate}[label=(\roman*)]
\item\label{it:interp} The field $K$ and its action on $\g$ are interpretable without parameters in the pure Lie ring $\g$.
\item If $K$ is infinite, then $K$ is algebraically closed, the dimension of $\g$ over $K$ is finite, and it is equal to the Morley rank of the pure Lie ring $\g$.
\end{enumerate}
\end{proposition}

\begin{proof}
We work in the pure Lie ring $\g$. It is connected. Since $\g=[\g,\g]$ is the sum of the connected groups $[a,\g]$ with $a\in\g$, rule~\ref{it:sum} gives a number $s$ and elements $a_1,\ldots,a_s\in\g$ such that
\begin{equation}\label{eq:gen}
 \g=[a_1,\g]+\cdots+[a_s,\g].
\end{equation}
We fix $s$, but not the elements. Consider all pairs $(a,b)$ with $a,b\in\g^s$ such that~\eqref{eq:gen} holds for $a=(a_1,\ldots,a_s)$ and such that
\[
 [a_1,x_1]+\cdots+[a_s,x_s]\ \longmapsto\ [b_1,x_1]+\cdots+[b_s,x_s]\qquad(x_1,\ldots,x_s\in\g)
\]
is a well-defined map $f_{a,b}\colon\g\to\g$ that commutes with all $\ad z$, $z\in\g$. This is a condition on $(a,b)$ that can be expressed by a formula without parameters. The map $f_{a,b}$ is additive, so it belongs to $K$. Conversely, let $f\in K$, and take any $a$ with~\eqref{eq:gen}. By~\eqref{eq:cent} the map $f$ sends $\sum_i[a_i,x_i]$ to $\sum_i[f(a_i),x_i]$. So $f=f_{a,b}$ with $b=(f(a_1),\ldots,f(a_s))$. Thus the maps $f_{a,b}$ are exactly the elements of $K$. Whether two pairs give the same map can be expressed without parameters, and the same holds for the sum and the composition of two maps and for the value of a map at a point. This proves~\ref{it:interp}.

Let $K$ be infinite. By Lemma~\ref{lem:field} it is algebraically closed, and $n=\dim_K\g$ is finite. There is a definable bijection between $\g$ and $K^n$. Hence $\rk\g=n\rk K\ge n$. To see that $\rk\g\le n$, choose a basis of $\g$ over $K$. Then $\g$ is isomorphic to the Lie ring on $K^n$ whose bracket is given by the structure constants of this basis. This Lie ring is definable in the field $K$, and in an algebraically closed field the set $K^n$ has rank $n$. So the rank of the pure Lie ring $\g$ is at most $n$, as we have noted above.
\end{proof}

\begin{corollary}\label{cor:reduction}
Theorem~\ref{thm:main} holds for an infinite simple Lie ring $\g$ of finite Morley rank if the centroid of $\g$ is infinite. In particular it holds in characteristic $0$.
\end{corollary}

\begin{proof}
The first assertion is Lemma~\ref{lem:schur} and Proposition~\ref{prop:centroid}. In characteristic $0$ the additive group of $\g$ is a vector space over $\QQ$, and multiplication by a rational number belongs to the centroid.
\end{proof}

\begin{remark}\label{rem:converse}
Conversely, let $K$ be an algebraically closed field and $\g$ a simple Lie algebra over $K$ of finite dimension $n$. Then $\g$ has finite Morley rank, since it is definable in $K$. It is simple also as a Lie ring. Indeed, if $I\ne0$ is an ideal of the ring, then $[I,\g]$ is an ideal of the algebra, since $c[x,y]=[x,cy]$ for $c\in K$, and it is not zero because $Z(\g)=0$. So $\g=[I,\g]\subseteq I$. The centroid of the ring $\g$ is $K$, because by Lemma~\ref{lem:schur} it is a field that contains $K$, and it has finite degree over $K$. By Proposition~\ref{prop:centroid} the pure Lie ring $\g$ has rank $n$. So the infinite simple Lie rings of finite Morley rank are, by Theorem~\ref{thm:main}, exactly the Lie rings that one obtains from the simple Lie algebras of finite dimension over algebraically closed fields by forgetting the field.
\end{remark}

\begin{remark}\label{rem:uniform}
The formulas in the proof of Proposition~\ref{prop:centroid} depend only on the number $s$. If $\g$ has dimension $n$ over an infinite centroid, then $s=n$ is possible, since one can choose $a_1,a_2,\ldots$ such that the dimension of $[a_1,\g]+\cdots+[a_j,\g]$ increases with $j$ until~\eqref{eq:gen} holds. So for a given rank of the pure Lie ring there is one interpretation of the centroid that works for all infinite simple Lie rings of this rank. Moreover, \eqref{eq:gen} holds whenever $a_1,\ldots,a_s$ generate $\g$ as a Lie algebra over $K$, because the elements $x$ with $[x,\g]\subseteq[a_1,\g]+\cdots+[a_s,\g]$ form a subalgebra. In characteristic different from $2$ and $3$ every simple Lie algebra of finite dimension over an algebraically closed field is generated by two elements \cite[Theorem~A]{Bois}. So there $s=2$ works for all ranks. We do not know whether one number $s$ is enough for all ranks in characteristics $2$ and $3$.
\end{remark}

\subsection{A finite centroid}

Let $p$ be a prime, and let $\Omega$ be an algebraic closure of $\Fp$. If $\g$ is a Lie ring of characteristic $p$, then
\[
 \gO=\Omega\otimes_{\Fp}\g
\]
is a Lie algebra over $\Omega$, with the bracket $[u\otimes x,v\otimes y]=uv\otimes[x,y]$.

\begin{proposition}\label{prop:finite}
Let $\g$ be a simple Lie ring of characteristic $p$ whose centroid $K$ is finite, with $p^c$ elements. Then $\gO$ is a direct sum of $c$ ideals $S_1,\ldots,S_c$, and every ideal of $\gO$ is the sum of some of them.
\end{proposition}

\begin{proof}
There are $c$ embeddings $\tau\colon K\to\Omega$, and $\Omega\otimes_{\Fp}K$ is the direct product of $c$ copies of $\Omega$, one for each $\tau$, where $u\otimes f$ has the coordinates $u\tau(f)$. Since $\gO=(\Omega\otimes_{\Fp}K)\otimes_K\g$, it follows that $\gO$ is the direct sum of the ideals $S_\tau=\Omega\otimes_{K,\tau}\g$.

We show that each $S_\tau$ is simple. Let $R$ be the ring generated by the identity of $\g$ and all $\ad x$. Every $r\in R$ is $K$-linear, and $1\otimes r$ preserves every ideal of $S_\tau$ since $1\otimes\ad x=\ad(1\otimes x)$. An $R$-submodule of $\g$ is the same as an ideal. So $\g$ is a simple $R$-module, and the ring of its endomorphisms is $K$. By Jacobson's density theorem there is, for elements $x_1,\ldots,x_j\in\g$ that are linearly independent over $K$ and for every $y\in\g$, a map $r\in R$ with $r(x_1)=y$ and $r(x_i)=0$ for $i\ge2$. Let $J\ne0$ be an ideal of $S_\tau$, and write an element $u\ne0$ of $J$ as $u_1\otimes x_1+\cdots+u_j\otimes x_j$ with $x_1,\ldots,x_j$ linearly independent over $K$ and $u_i\in\Omega$ not zero. With $r$ as above, $J$ contains $(1\otimes r)(u)=u_1\otimes y$. Hence $J=S_\tau$. Since $[\g,\g]=\g$, the Lie algebra $S_\tau$ is not abelian. So it is simple, and its centre is zero.

Now let $J$ be any ideal of $\gO$. If the projection of $J$ to $S_\tau$ is not zero, then there are $u\in J$ and $v\in S_\tau$ with $[u,v]\ne0$. This element lies in $J\cap S_\tau$, which is an ideal of $S_\tau$. So $S_\tau\subseteq J$. Hence $J$ is the sum of those $S_\tau$ to which it has a projection that is not zero.
\end{proof}

\section{A group of commuting derivations}\label{sec:der}

From now on $\g$ is an infinite simple Lie ring of finite Morley rank whose characteristic is a prime number $p$. In this section we construct a connected group $A$ of commuting derivations of $\g$ that plays the role of a torus. Its elements act by scalars on the quotients of a finite series of $\g$, where each quotient has a field of its own, and $a\mapsto a^p$ maps $A$ onto itself. The result is Proposition~\ref{prop:torus}. In the terminology of Zamour, $A$ is a torus for the map $a\mapsto a^p$ \cite[Definition~3.4]{Zamour}.

We first find a nilpotent subring of $\g$ that contains an element $h$ for which $\ad h$ is not nilpotent. This is the only place in the proof of Theorem~\ref{thm:main} where Theorem~\ref{thm:minimal} is used. If we choose the subring as small as possible, then it acts on the quotients through commuting maps, and the group $A$ consists of sums of high $p$-th powers of its elements.

\subsection{Modules}

Let $L$ be a connected Lie ring of characteristic $p$. An \emph{$L$-module} is a connected abelian group $V$ with $pV=0$ and with a definable action of $L$, that is, with a definable additive map from $L$ to the endomorphisms of $V$ that takes brackets to commutators. A submodule is a definable subgroup that is mapped into itself by $L$. We call $V$ \emph{irreducible} if $V\ne0$ and if every proper submodule of $V$ is finite. Let $G$ be a definable Lie ring containing $L$, and let $U\le V$ be definable additive subgroups of $G$ invariant under $L$. If $V$ is connected and $pV=0$, the adjoint action makes $V$ and $V/U$ into $L$-modules.

Every $L$-module $V$ has a series
\[
 0=V_0<V_1<\cdots<V_m=V
\]
of connected submodules such that all quotients $V_i/V_{i-1}$ are irreducible. We get $V_i$ from $V_{i-1}\ne V$ by taking a minimal infinite submodule of $V/V_{i-1}$. It is connected, since its component is a submodule as well. So its preimage $V_i$ is connected by~\ref{it:ext}. The ranks increase, and the series ends. A given series of connected submodules can be refined to such a series.

\begin{lemma}\label{lem:scalars}
Let $V$ be an irreducible $L$-module on which $L$ acts nontrivially and $[L,L]$ acts trivially. Let $F$ be the ring of endomorphisms of $V$ that is generated by the identity and the image of $L$. Then $F$ and its action on $V$ are definable, and $F$ is an infinite field.
\end{lemma}

\begin{proof}
Let $C$ be the image of $L$ in the endomorphisms of $V$. It is a connected definable group of endomorphisms, and its elements commute with each other. So $F$ is commutative. Choose $w\in V$ with $Cw\ne0$. For every $r\in F$ the group $rCw$ is connected. The sum of all these groups is a connected submodule of $V$ by~\ref{it:sum}. It contains the infinite group $Cw$, so it is equal to $V$. By~\ref{it:sum} again there are $b_1,\ldots,b_s\in F$ with
\[
 V=b_1Cw+\cdots+b_sCw.
\]
In particular $V=Fw$. If $r\in F$ and $rw=0$, then $rV=rFw=Frw=0$, hence $r=0$. So $r\mapsto rw$ is a bijection from $F$ to $V$, and $F=b_1C+\cdots+b_sC$. This shows that $F$, its operations and its action on $V$ are definable, and that $F$ is infinite. Let $0\ne r\in F$. Then $rV$ is a connected submodule and not zero, so that $rV=V$. Hence there is $t\in F$ with $rtw=w$, and $rt=1$. So $F$ is a field.
\end{proof}

\begin{lemma}\label{lem:last}
Let $L$ be nilpotent, let $V$ be an irreducible $L$-module on which $L$ acts nontrivially, and let $j$ be the largest number such that $\gamma_j(L)$ acts nontrivially on $V$. Then every element of $\gamma_j(L)$ that does not act as zero on $V$ acts as a surjective map. In particular, it does not act as a nilpotent map.
\end{lemma}

\begin{proof}
Let $l\in\gamma_j(L)$. Since $[l,L]\subseteq\gamma_{j+1}(L)$ acts trivially, the action of $l$ commutes with the action of $L$. So the kernel of $l$ in $V$ is a submodule. If $l$ does not act as zero, then this submodule is proper, hence finite, and $l$ acts as a surjective map by~\ref{it:onto}.
\end{proof}

\subsection{A nilpotent subring}

\begin{proposition}\label{prop:nil}
There is a connected nilpotent subring $L$ of $\g$ with an element $h$ such that the map $\ad h\colon\g\to\g$ is not nilpotent.
\end{proposition}

The plan of the proof is this. We take a connected subring $B$ of $\g$ that is minimal among those that are not nilpotent, and a proper connected subring of maximal rank in $B$, say $L$. Either $L$ itself has the desired property, or $B/L$ is abelian. In the second case the kernel of a high power of $\ad h$ on $B$ has this property, for a suitable $h\in B$.

\begin{proof}
Since $[\g,\g]=\g$, the connected ring $\g$ is not nilpotent. Let $B$ be a connected subring of $\g$ that is not nilpotent and has the least rank among all such subrings. Then every proper connected subring of $B$ is nilpotent. Let $L$ be a proper connected subring of $B$ of the largest possible rank; here $L=0$ is allowed. We look at the $L$-module $B/L$ and distinguish two cases.

\textit{Case 1. The ring $L$ acts nontrivially on one of the irreducible quotients of a series of submodules of $B/L$.} By Lemma~\ref{lem:last} some element $h$ of $L$ does not act as a nilpotent map on this quotient. So $\ad h$ is not nilpotent on $\g$, and $L$ and $h$ have the desired property.

\textit{Case 2. The ring $L$ acts trivially on all these quotients.} We show first that $L$ is an ideal of $B$ and that $B/L$ is abelian. By assumption there is a connected subgroup $V$ of $B$ with $L<V$ and $[L,V]\subseteq L$. So $V$ is contained in $N=\{x\in B:[x,L]\subseteq L\}$, which is a definable subring of $B$ by the Jacobi identity. The connected subring $N^\circ$ contains $V$, and its rank is larger than the rank of $L$. By the choice of $L$ we have $N^\circ=B$, and $L$ is an ideal of $B$. Let $E$ be a definable subring of $B$ with $L\subseteq E\ne B$. Then $E^\circ$ is a proper connected subring that contains $L$, hence $E^\circ=L$, and $E/L$ is finite. So all proper definable subrings of the connected Lie ring $B/L$ are finite. By Theorem~\ref{thm:minimal} it is abelian. Thus $[B,B]\subseteq L$.

Now we refine the series $B\ge L=\gamma_1(L)\ge\gamma_2(L)\ge\cdots\ge0$ of connected ideals of $B$ to a series
\[
 0=B_0<B_1<\cdots<B_m=B
\]
of connected ideals of $B$ whose quotients are irreducible $B$-modules. Since $[L,B]\subseteq L$ and $[L,\gamma_j(L)]\subseteq\gamma_{j+1}(L)$, the ring $L$ acts trivially on these quotients, and so does $[B,B]$. By Lemma~\ref{lem:scalars} every element of $B$ acts on each quotient $B_i/B_{i-1}$ as zero or as a bijection. If all of $B$ acted trivially on all quotients, then $B$ would be nilpotent. So there is $h\in B$ such that $T=\ad h\colon B\to B$ acts on at least one quotient as a bijection. In particular $T$ is not nilpotent.

If $v\in B_i$ and $T^j(v)=0$ for some $j$, then already $T^i(v)=0$. This follows by induction on $i$. If $T$ acts on $B_i/B_{i-1}$ as a bijection, then $v\in B_{i-1}$. If it acts as zero, then $T(v)\in B_{i-1}$.

Let $q$ be a power of $p$ with $q\ge m$. If $T(T^q(v))=0$ for some $v\in B$, then $T^m(v)=0$ by what we have just shown, and $T^q(v)=0$. So $T$ is injective on the connected group $T^q(B)$. Hence $T^q$ maps this group onto itself by~\ref{it:onto}, and
\[
 B=\ker T^q\oplus T^q(B).
\]
Indeed, for $v\in B$ there is $v'\in T^q(B)$ with $T^q(v')=T^q(v)$, and $v=(v-v')+v'$. Put $L'=\ker T^q$. It is the image of $B$ under the projection, hence connected. It is a subring, since $T^q$ is a derivation by~\ref{it:derq}. It contains $h$, and it is not equal to $B$. So $L'$ is nilpotent by the choice of $B$, and $L'$ and $h$ have the desired property.
\end{proof}

\subsection{The group of derivations}

\begin{proposition}\label{prop:torus}
There are a series $0=\g_0<\g_1<\cdots<\g_m=\g$ of connected subgroups, a nonempty set $I\subseteq\{1,\ldots,m\}$, an infinite definable field $F_i$ for each $i\in I$ that acts definably on $V_i=\g_i/\g_{i-1}$, a connected definable group $A$ of derivations of $\g$ that commute with each other, and definable homomorphisms $\alpha_i\colon A\to F_i$ for $i\in I$ such that the following holds.
\begin{enumerate}[label=(\roman*)]
\item\label{it:tscal} Every $a\in A$ maps each $\g_i$ into itself. It acts on $V_i$ as the scalar $\alpha_i(a)$ if $i\in I$, and as zero if $i\notin I$.
\item\label{it:tinj} For every $i\in I$ the group $\alpha_i(A)$ is infinite. If $a\in A$ and $\alpha_i(a)=0$ for all $i\in I$, then $a=0$.
\item\label{it:tfrob} The map $\Phi\colon a\mapsto a^p$ is an automorphism of the group $A$.
\end{enumerate}
\end{proposition}

\begin{proof}
Among the subrings $L$ as in Proposition~\ref{prop:nil} choose one of least rank, and let $h\in L$ be an element for which $\ad h$ is not nilpotent on $\g$. Let $0=\g_0<\cdots<\g_m=\g$ be a series of connected $L$-submodules of $\g$ with irreducible quotients $V_i=\g_i/\g_{i-1}$, and let $I$ be the set of all $i$ such that $L$ acts nontrivially on $V_i$. It is not empty, since otherwise $(\ad h)^m=0$.

\textit{The ring $[L,L]$ acts trivially on all $V_i$.} Suppose that it acts nontrivially on $V_i$, and let $j$ be the largest number such that $\gamma_j(L)$ acts nontrivially on $V_i$. Then $j\ge2$. By Lemma~\ref{lem:last} there is $l\in\gamma_j(L)$ such that $\ad l$ is not nilpotent on $\g$. But $\gamma_j(L)$ is a connected nilpotent subring, and it is a proper subring of $L$, since $L$ is nilpotent. So its rank is less than the rank of $L$. This contradicts the choice of $L$.

By Lemma~\ref{lem:scalars} there are, for every $i\in I$, an infinite definable field $F_i$ that acts on $V_i$ and a definable homomorphism $\mu_i\colon L\to F_i$, not zero, such that every $l\in L$ acts on $V_i$ as the scalar $\mu_i(l)$.

\textit{High powers.} For $l\in L$ we denote the map $\ad l\colon\g\to\g$ also by $l$. Let $q$ be a power of $p$ that is at least $m$ and at least the class of $L$. For $l,l'\in L$ the commutator of $l^q$ and $l'$ is the adjoint map of $(\ad l)^q(l')$ by~\ref{it:comm}, and $(\ad l)^q(l')\in\gamma_{q+1}(L)=0$. So the maps $l^q$ with $l\in L$ commute with each other. Let $R$ be the commutative ring they generate without adjoining the identity of $\g$. An element $r\in R$ acts on $V_i$ as a scalar $r_i\in F_i$ if $i\in I$, and as zero if $i\notin I$. If all $r_i$ are zero, then $r$ maps each $\g_i$ into $\g_{i-1}$, hence $r^m=0$, and therefore
\begin{equation}\label{eq:nilq}
 r^q=0.
\end{equation}
For $l,l'\in L$ we apply this to $r=(l+l')^q-l^q-l'^q$. Here $r_i=(\mu_i(l)+\mu_i(l'))^q-\mu_i(l)^q-\mu_i(l')^q=0$. So~\eqref{eq:nilq} gives
\[
 (l+l')^{q^2}=l^{q^2}+l'^{q^2},
\]
since $R$ is commutative and has characteristic $p$. Thus $l\mapsto l^{q^2}$ is additive, and for every $j\ge0$ so is $l\mapsto l^{q^2p^j}$. Let $A_j$ be the image of $L$ under this last map. It is a connected definable group of endomorphisms of $\g$. Its elements are derivations by~\ref{it:derq}, and they commute with the elements of all the other groups $A_{j'}$. We put
\[
 A=A_0+A_1+A_2+\cdots.
\]
Every $a\in A$ has the form $a=r^q$ with an element $r=\sum_jl_j^{qp^j}$ of $R$. So it acts on $V_i$ as the scalar $\alpha_i(a)=r_i^q$ if $i\in I$, and as zero if $i\notin I$. If $\alpha_i(a)=0$ for all $i\in I$, then all $r_i$ are zero, and $a=r^q=0$ by~\eqref{eq:nilq}. So the homomorphism
\[
 A\longrightarrow\prod_{i\in I}F_i,\qquad a\longmapsto(\alpha_i(a))_{i\in I},
\]
is injective. For each $j$ the image of $A_0+\cdots+A_j$ is the image of a definable homomorphism from $L^{j+1}$, and by injectivity we can use any preimage in $L^{j+1}$ to define the action. These connected subgroups of $\prod_{i\in I}F_i$ form an increasing chain, so by~\ref{it:same} they stabilise and $A$ is definable and connected. This proves~\ref{it:tscal} and the second part of~\ref{it:tinj}. For the first part note that $\alpha_i(l^{q^2})=\mu_i(l)^{q^2}$ is not zero for some $l\in L$. So $\alpha_i(A)$ is a connected group and not zero, hence infinite.

Since the elements of $A$ commute, $\Phi$ is additive. It maps $A_j$ onto $A_{j+1}$, and therefore $A$ into $A$. It is injective by~\ref{it:tinj}, because $\alpha_i(a^p)=\alpha_i(a)^p$. By~\ref{it:onto} it is surjective.
\end{proof}

\section{Points over finite fields}\label{sec:finite}

We keep the notation of Proposition~\ref{prop:torus}. The fields $F_i$ need not have anything to do with each other, and they may carry additional definable structure. In this section we look at those elements of $A$ whose coordinates $\alpha_i(a)$ are algebraic over $\Fp$. We show that there are enough of them, and we study the relations between the coordinates that are going to appear in Section~\ref{sec:count}.

Let $\Omega$ be an algebraic closure of $\Fp$. Every $F_i$ is an algebraically closed field of characteristic $p$ by Lemma~\ref{lem:field}. We choose an embedding of $\Omega$ into each $F_i$ and regard $\Omega$ as a subfield of $F_i$. The map $x\mapsto x^p$ on $\Omega$ and on $F_i$ is denoted by $\varphi$. By Proposition~\ref{prop:torus}\ref{it:tfrob} the map $\Phi\colon a\mapsto a^p$ is an automorphism of the group $A$, and
\[
 \alpha_i(\Phi(a))=\varphi(\alpha_i(a))\qquad(a\in A,\ i\in I).
\]
We call $a\in A$ \emph{periodic} if $\Phi^r(a)=a$ for some $r\ge1$. Then $\alpha_i(a)$ lies in the field with $p^r$ elements for all $i\in I$. By Proposition~\ref{prop:torus}\ref{it:tinj} the kernel of $\Phi^r-1$ in $A$ is finite for every $r\ge1$. Here and below $1$ stands for the identity.

Zamour calls the periodic elements semisimple \cite[Definition~3.18]{Zamour}, and shows that a torus inside the additive group of a field of finite Morley rank is the smallest definable group that contains its semisimple elements \cite[Proposition~3.20]{Zamour}. The following lemma can be deduced from this. We give a direct proof.

\begin{lemma}\label{lem:periodic}
For every $i\in I$ some periodic $v\in A$ satisfies $\alpha_i(v)\ne0$.
\end{lemma}

\begin{proof}
First we write the field $F_i$ as the image of a power of $A$ under a map that is compatible with a power of $\Phi$. Let $U=\alpha_i(A)$. This is a connected subgroup of $F_i$ and not zero. By~\ref{it:sum} the sum $U'$ of all groups $bU$ with $b\in\Omega$ is definable, and there are $b_1,\ldots,b_s\in\Omega$ with $U'=b_1U+\cdots+b_sU$. The set $\{c\in F_i:cU'\subseteq U'\}$ is a definable subring of $F_i$ that contains the infinite field $\Omega$. By Lemma~\ref{lem:field} it is equal to $F_i$. So $U'$ is an ideal of $F_i$, and $U'=F_i$. Hence the homomorphism
\[
 \pi\colon A^s\longrightarrow F_i,\qquad \pi(x_1,\ldots,x_s)=b_1\alpha_i(x_1)+\cdots+b_s\alpha_i(x_s),
\]
is surjective. Let $\Phi$ act on $A^s$ in each coordinate, and choose $r\ge1$ with $\varphi^r(b_j)=b_j$ for all $j$. Then $\pi\circ\Phi^r=\varphi^r\circ\pi$.

Now we find a periodic point of $A^s$ in the fibre over $1\in F_i$. Let $H$ be the kernel of $\pi$, and let $x\in A^s$ with $\pi(x)=1$. The automorphism $\Phi^r$ of $A^s$ maps $H$ onto $H$, hence $H^\circ$ onto $H^\circ$, and it maps the coset $x+H=\pi^{-1}(1)$ onto itself. So it permutes the finitely many cosets of $H^\circ$ in $x+H$. It follows that there is a multiple $r'\ge1$ of $r$ with $\Phi^{r'}(x)-x\in H^\circ$. The map $\Phi^{r'}-1$ has a finite kernel on $A^s$, and it maps the connected group $H^\circ$ into itself. By~\ref{it:onto} it maps $H^\circ$ onto itself. So there is $y\in H^\circ$ with $(\Phi^{r'}-1)(y)=(\Phi^{r'}-1)(x)$. Then $\Phi^{r'}(x-y)=x-y$ and $\pi(x-y)=1$. Hence all coordinates of $x-y$ are periodic, and at least one of them is not in the kernel of $\alpha_i$.
\end{proof}

By Lemma~\ref{lem:periodic} there are a number $N\ge1$ and elements $v_i\in A$ for $i\in I$ such that
\[
 \Phi^N(v_i)=v_i\quad\text{and}\quad\alpha_i(v_i)\ne0\qquad\text{for all }i\in I.
\]
We fix $N$ and these elements. For $k\ge0$ let
\[
 n=Np^k,\qquad E=\FF_{p^n}\subseteq\Omega,\qquad W=\{a\in A:\Phi^n(a)=a\}.
\]
These objects depend on $k$, and the aim of the next section is a comparison of different $k$. The group $W$ is finite, and $\alpha_i(W)\subseteq E$ for all $i\in I$.

\begin{lemma}\label{lem:indep}
Let $i\in I$. The $p^k$ maps $\varphi^{Nj}\circ\alpha_i\colon W\to E$ with $0\le j<p^k$ are linearly independent over $\Fp$.
\end{lemma}

\begin{proof}
The map $\Phi^N-1\colon A\to A$ has a finite kernel, so it is surjective. Hence there is $w\in A$ with $(\Phi^N-1)^{p^k-1}(w)=v_i$. In characteristic $p$ we have $(\Phi^N-1)^{p^k}=\Phi^n-1$, so that $(\Phi^n-1)(w)=(\Phi^N-1)(v_i)=0$ and $w\in W$. Put $z=\alpha_i(w)\in E$ and $t=\varphi^N$. Then
\begin{equation}\label{eq:height}
 (t-1)^{p^k-1}(z)=\alpha_i(v_i)\ne0\qquad\text{and}\qquad(t-1)^{p^k}(z)=0.
\end{equation}
Suppose that $\sum_jc_jt^j(z)=0$ with coefficients $c_j\in\Fp$ that are not all zero. The polynomial $\sum_jc_jX^j$ has degree less than $p^k$. So its greatest common divisor with $(X-1)^{p^k}$ is $(X-1)^e$ for some $e<p^k$, and $(t-1)^e(z)=0$. This contradicts~\eqref{eq:height}. So the elements $t^j(z)=\varphi^{Nj}(\alpha_i(w))$ with $0\le j<p^k$ are linearly independent, and a fortiori the maps are.
\end{proof}

The next lemma is the heart of the proof. Its point is that the bound does not depend on $k$.

\begin{lemma}\label{lem:few}
Let $i,j,l\in I$, where repetitions are allowed. There are at most $4N^2$ pairs $(r,s)$ of numbers with $0\le r,s<n$ and
\begin{equation}\label{eq:relation}
 \varphi^r\circ\alpha_i+\varphi^s\circ\alpha_j=\alpha_l\qquad\text{on }W.
\end{equation}
\end{lemma}

\begin{proof}
Let $G$ be the group of automorphisms of the field $E$ that is generated by $t=\varphi^N$. It is cyclic of order $p^k$. The group ring $\Fp[G]$ acts on the additive maps $f\colon W\to E$ by composition. We call $f$ \emph{free} if $uf\ne0$ for every $u\ne0$ in $\Fp[G]$. By Lemma~\ref{lem:indep} the restrictions of all $\alpha_i$ to $W$ are free. So are the maps $\varphi^b\circ\alpha_i$, because $\varphi^b$ is injective and commutes with $G$.

We fix the residues $b$ of $r$ and $c$ of $s$ modulo $N$. There are $N^2$ choices. If~\eqref{eq:relation} holds, then
\begin{equation}\label{eq:xy}
 xf+yg=h,
\end{equation}
where $f=\varphi^b\circ\alpha_i$, $g=\varphi^c\circ\alpha_j$ and $h=\alpha_l$ are free maps on $W$, and $x=t^{(r-b)/N}$ and $y=t^{(s-c)/N}$ are elements of $G$. We show that for given free maps $f,g,h$ there are at most four pairs $(x,y)\in G\times G$ with~\eqref{eq:xy}.

If $(x,y)$ and $(x,y')$ are solutions, then $(y-y')g=0$ and hence $y=y'$. So each of the two entries of a solution determines the other one. Suppose that there are two different solutions. If $(x_1,y_1)$ is one of them, we replace $f$ by $x_1f$ and $g$ by $y_1g$. These maps are free as well, and the solution becomes $(1,1)$. So we may assume that $f+g=h$. Let $(x,y)$ be another solution. Then $x\ne1$ and $y\ne1$. Moreover $x\ne y$, since otherwise $xh=xf+xg=h$ and $x=1$.

Let $(x',y')$ be a solution different from these two. We subtract $f+g=h$ from the equations of the other solutions and get
\[
 (x-1)f=-(y-1)g,\qquad(x'-1)f=-(y'-1)g.
\]
We multiply the first equation by $y'-1$ and the second one by $y-1$. Then the right-hand sides agree, so that $(y'-1)(x-1)f=(y-1)(x'-1)f$. Since $f$ is free, $(y'-1)(x-1)=(y-1)(x'-1)$, that is,
\[
 xy'+y+x'=x'y+x+y'\qquad\text{in }\Fp[G].
\]
Both sides are sums of three elements of the basis $G$ of $\Fp[G]$. The element $x$ does not occur on the left-hand side. Indeed $x\ne xy'$, because $y'=1$ would give the solution $(1,1)$, and $x\ne y$ has been shown, and $x\ne x'$, because $x=x'$ would give the solution $(x,y)$. So the coefficient of $x$ on the right-hand side is divisible by $p$. This coefficient is $1$ plus the number of those of the two equations
\[
 x'y=x\qquad\text{and}\qquad y'=x
\]
that hold. Since $1$ is not divisible by $p$, at least one of them holds, that is, $x'=xy^{-1}$ or $y'=x$. One entry of a solution determines the other one. So there are at most two solutions $(x',y')$ of this kind, and at most four solutions in all.
\end{proof}

\section{Counting degrees}\label{sec:count}

In this section we finish the proof of Theorem~\ref{thm:main}. By Corollary~\ref{cor:reduction} we have to show that the centroid of $\g$ is infinite. We keep the notation of Sections~\ref{sec:der} and~\ref{sec:finite}, in particular the numbers $N$ and $n=Np^k$ and the finite group $W\subseteq A$, which depends on $k$. We consider the Lie algebra $\gO=\Omega\otimes_{\Fp}\g$ over $\Omega$. Every $a\in W$ acts on it as the derivation $1\otimes a$.

\subsection{The grading}

For a map $\lambda\colon W\to\Omega$ let
\[
 \gO(\lambda)=\{u\in\gO:(1\otimes a)(u)=\lambda(a)u\ \text{ for all }a\in W\}.
\]
We call $\lambda$ a \emph{degree} if $\gO(\lambda)\ne0$, and we call the elements of $\gO(\lambda)$ homogeneous of degree $\lambda$. Since the elements of $W$ act as derivations,
\begin{equation}\label{eq:add}
 [\gO(\lambda),\gO(\mu)]\subseteq\gO(\lambda+\mu).
\end{equation}

\begin{lemma}\label{lem:degrees}
The Lie algebra $\gO$ is the direct sum of the spaces $\gO(\lambda)$, where $\lambda$ runs over all degrees. The degrees that are not zero are the maps $\varphi^r\circ\alpha_i|_W$ with $i\in I$ and $0\le r<n$. There are at least $p^k$ of them.
\end{lemma}

\begin{proof}
For $a\in W$ we have $a^{p^n}=\Phi^n(a)=a$. So $1\otimes a$ is a zero of the polynomial $X^{p^n}-X$, which has $p^n$ different zeros in $\Omega$. Hence $1\otimes a$ is diagonalisable. Since $W$ is finite and its elements commute, $\gO$ is the direct sum of the simultaneous eigenspaces $\gO(\lambda)$. The projections onto these spaces are polynomials in the finitely many maps $1\otimes a$, so they preserve each $\Omega\otimes\g_i$ and induce the corresponding projections on $\Omega\otimes V_i$. Thus $\gO(\lambda)\ne0$ if and only if the simultaneous eigenspace for $\lambda$ in $\Omega\otimes V_i$ is nonzero for some $i$.

If $i\notin I$, then $W$ acts on $V_i$ as zero, and $\Omega\otimes V_i$ contributes only the degree $0$. Let $i\in I$. The finite field $E$ is a subfield of $F_i$, and an element $a\in W$ acts on $V_i$ as the scalar $\alpha_i(a)\in E$. The maps $\varphi^r$ with $0\le r<n$ are the $n$ different embeddings of $E$ into $\Omega$. So
\[
 \Omega\otimes_{\Fp}E\longrightarrow\Omega^n,\qquad u\otimes e\longmapsto(u\varphi^r(e))_{0\le r<n},
\]
is an isomorphism of algebras over $\Omega$. Thus $\Omega\otimes E$ is the direct sum of $n$ lines over $\Omega$, and on the line with number $r$ an element $1\otimes e$ acts as multiplication by $\varphi^r(e)$. As $V_i$ is a vector space over $E$ and not zero, $\Omega\otimes V_i$ is a direct sum of copies of $\Omega\otimes E$. So the degrees that come from $V_i$ are the maps $\varphi^r\circ\alpha_i|_W$ with $0\le r<n$. By Lemma~\ref{lem:indep} the map $\alpha_i|_W$ is not zero. Hence none of these degrees is zero, and for a fixed $i$ those with $r=Nj$ and $0\le j<p^k$ are different from each other.
\end{proof}

\begin{example}\label{ex:sl2}
Let $\g=\slt(K)$ with the usual basis $e,h,f$, where $K$ is an algebraically closed field of characteristic $p\ne2$. The maps $\frac12\ad(ah)$ with $a\in K$ form a group $A$ as in Proposition~\ref{prop:torus}. It acts on $Ke$ by the scalars $a$, on $Kh$ as zero, and on $Kf$ by the scalars $-a$. Here one can take $N=1$. Then $n=p^k$, and $W$ consists of the maps with $a\in E$. The degrees are $0$ and $\pm\varphi^r$ with $0\le r<n$. The maps $\varphi^r\colon E\to E$ with $0\le r<n$ are linearly independent over $E$. Hence the sum of two degrees $\pm\varphi^r$ and $\pm\varphi^s$ with $r\ne s$ is not a degree, and the corresponding homogeneous elements commute. In fact $\gO$ is a direct sum of $n$ ideals, one for each $r$, and only the degrees $\varphi^r$, $-\varphi^r$ and $0$ occur in the ideal with number $r$. As $k$ grows, these decompositions of the same Lie algebra $\gO$ have arbitrarily many nonzero summands. The next lemma says that something similar is true in general.
\end{example}

\subsection{Ideals with few degrees}

For $\lambda\ne0$ the ideal generated by $\gO(\lambda)$ is spanned by iterated brackets that start from elements of this component, and every homogeneous factor adds its degree. Why do longer and longer brackets not lead to more and more degrees? By Lemma~\ref{lem:few} the elements of $\gO(\lambda)$ commute with the components of all but a bounded number of degrees. The Jacobi identity will show that we need only additional factors whose degree is zero or one of the few exceptions for $\lambda$. So the bracket to which the outermost additional factor of nonzero degree is applied can have only a bounded number of degrees if the result is not zero, however long it is.

\begin{lemma}\label{lem:ideal}
There is a number $M$ that does not depend on $k$ and has the following property. For every degree $\lambda\ne0$ the ideal of $\gO$ that is generated by $\gO(\lambda)$ is contained in the sum of at most $M$ of the spaces $\gO(\mu)$.
\end{lemma}

\begin{proof}
Let $\Lambda$ be the set of all degrees that are not zero. Fix $\lambda\in\Lambda$, and let $\Gamma$ be the set of all $\mu\in\Lambda$ such that $\lambda+\mu$ is a degree, possibly zero.

\textit{The set $\Gamma$ has at most $M_0=4N^2|I|^2+1$ elements.} By Lemma~\ref{lem:degrees} we can write $\lambda=\varphi^r\circ\alpha_i$ on $W$. We fix $r$ and $i$. Let $\mu\in\Gamma$ be different from $-\lambda$. Then there are $j,l\in I$ and $0\le s,t<n$ with $\mu=\varphi^s\circ\alpha_j$ and $\lambda+\mu=\varphi^t\circ\alpha_l$ on $W$. Since $\varphi^n$ is the identity on $E$, we may compute with exponents modulo $n$. We get
\[
 \varphi^{r-t}\circ\alpha_i+\varphi^{s-t}\circ\alpha_j=\alpha_l\qquad\text{on }W.
\]
For given $j$ and $l$ there are at most $4N^2$ possibilities for the pair of residues of $r-t$ and $s-t$ modulo $n$, by Lemma~\ref{lem:few}. Since $r$ is fixed, this pair determines $s$ and hence $\mu$. There are $|I|^2$ pairs $(j,l)$, and the exception $-\lambda$ gives one more element at most.

\textit{A description of the ideal.} Let $P$ be the sum of $\gO(0)$ and of all $\gO(\mu)$ with $\mu\in\Gamma$, and let $Z$ be the sum of all $\gO(\mu)$ with $\mu\in\Lambda\setminus\Gamma$. Then $\gO=P\oplus Z$, and $[Z,\gO(\lambda)]=0$ by~\eqref{eq:add} and the definition of $\Gamma$. Let $J$ be the linear span of all brackets
\begin{equation}\label{eq:long}
 [u_1,[u_2,\ldots,[u_j,v]\ldots]]
\end{equation}
with $j\ge0$, $v\in\gO(\lambda)$ and homogeneous elements $u_1,\ldots,u_j$ of $P$. We claim that $J$ is an ideal of $\gO$. It is clear that $[P,J]\subseteq J$. We show by induction on $j$ that $[z,w]\in J$ for every $z\in Z$ and every bracket $w$ as in~\eqref{eq:long}. For $j=0$ we have $[z,w]=0$. Let $w=[u_1,w']$, where $w'$ has $j-1$ factors $u_2,\ldots,u_j$. Then
\[
 [z,w]=[[z,u_1],w']+[u_1,[z,w']].
\]
By induction $[z,w']\in J$, so the second term is in $J$. We write $[z,u_1]=u+z'$ with $u\in P$ and $z'\in Z$. Then $[u,w']\in J$, and $[z',w']\in J$ by induction. This proves the claim. So $J$ is the ideal generated by $\gO(\lambda)$.

\textit{The degrees in $J$.} Let $w\ne0$ be a bracket as in~\eqref{eq:long}. If all $u_i$ have degree $0$, then $w$ has degree $\lambda$. Otherwise let $u_i$ be the first factor, counted from the left, whose degree $\mu$ is not zero. Then $\mu\in\Gamma$, and $w$ has the same degree as $[u_i,w']$ with the bracket $w'=[u_{i+1},\ldots,[u_j,v]\ldots]$. Let $\nu$ be the degree of $w'$. Then $\nu$ is zero or an element of $\Lambda$ for which $\mu+\nu$ is a degree. For a given $\mu$ there are at most $M_0+1$ such $\nu$, by the first step applied to $\mu$ in place of $\lambda$. So the degree of $w$ is $\lambda$ or one of at most $M_0(M_0+1)$ sums $\mu+\nu$. Hence $M=1+M_0(M_0+1)$ has the desired property. It depends only on $N$ and $|I|$.
\end{proof}

\subsection{The end of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Corollary~\ref{cor:reduction} we may assume that the characteristic of $\g$ is a prime $p$, and it suffices to show that the centroid of $\g$ is infinite. Suppose that it is finite, with $p^c$ elements. By Proposition~\ref{prop:finite} there are ideals $S_1,\ldots,S_c$ of $\gO$ such that every ideal of $\gO$ is the sum of some of them. This number $c$ does not depend on $k$.

For a degree $\lambda\ne0$ let $J_\lambda$ be the ideal generated by $\gO(\lambda)$. For each of the ideals $S_1,\ldots,S_c$ that is contained in some $J_\lambda$ we choose one such $\lambda$. We obtain at most $c$ degrees $\lambda_1,\lambda_2,\ldots$, and every $J_\lambda$ is contained in the sum of the ideals $J_{\lambda_1},J_{\lambda_2},\ldots$. By Lemma~\ref{lem:ideal} at most $cM$ degrees occur in this sum. But it contains $\gO(\lambda)$ for every degree $\lambda\ne0$. So there are at most $cM$ degrees different from zero. By Lemma~\ref{lem:degrees} there are at least $p^k$. Hence $p^k\le cM$ for every $k\ge0$, where $c$ and $M$ do not depend on $k$. This is absurd. So the centroid of $\g$ is infinite.
\end{proof}

\section{Consequences}\label{sec:conseq}

We now prove the remaining results of the introduction, except for Corollary~\ref{cor:type}. The characteristic is arbitrary again.

\subsection{Isomorphisms and categoricity}

\begin{proof}[Proof of Corollary~\ref{cor:iso}]
\ref{it:semi} Put $\sigma(c)=u\circ c\circ u^{-1}$ for $c\in K$. Since $u$ is an isomorphism of Lie rings, $\sigma(c)$ belongs to $K'$, and $\sigma\colon K\to K'$ is an isomorphism of fields with $u(cx)=\sigma(c)u(x)$. An element of $K'$ is a map on $\g'$, so $\sigma(c)$ is determined by this equation.

\ref{it:cat} Let $n$ be the dimension of $\g$ over $K$. By Proposition~\ref{prop:centroid}\ref{it:interp} there are formulas without parameters that define in $\g$ an algebraically closed field and an action of this field on $\g$ for which the bracket is bilinear and $\g$ has dimension $n$. That these formulas do this is expressed by a set of sentences on the Lie ring $\g$.

Let $\g_1$ and $\g_2$ be two models of the theory of the pure Lie ring $\g$ that have the same uncountable cardinality $\kappa$. Then the formulas define algebraically closed fields $K_1$ and $K_2$ that act on them in this way. Both fields have cardinality $\kappa$ and the same characteristic. Fix a basis of $\g_1$ over $K_1$, and let $c_1$ be the finite family of its structure constants. We claim that $\g_2$ has a basis over $K_2$ with structure constants $c_2$ such that $c_2$ satisfies in the field $K_2$ the same formulas without parameters as $c_1$ in $K_1$. This is enough. For then there is an isomorphism between the subfields generated by $c_1$ and by $c_2$ that takes $c_1$ to $c_2$. Over these countable subfields $K_1$ and $K_2$ have the same transcendence degree $\kappa$. So the isomorphism extends to one from $K_1$ to $K_2$, and the two bases give an isomorphism from $\g_1$ to $\g_2$.

To prove the claim, start with an arbitrary basis of $\g_2$. All other bases arise from it by invertible matrices over $K_2$, and the new structure constants are rational functions of the entries of the matrix, with coefficients that depend on the old structure constants. Let $\psi_1,\ldots,\psi_j$ be finitely many formulas that hold for $c_1$ in $K_1$. The sentence that there is a basis whose structure constants satisfy $\psi_1,\ldots,\psi_j$ is true in $\g_1$, hence in $\g_2$. So the conditions on the matrix that all formulas valid for $c_1$ impose are finitely satisfiable in $K_2$. They contain finitely many parameters and finitely many variables. An uncountable algebraically closed field is saturated, so there is a matrix that satisfies all of them.
\end{proof}

\subsection{Centralisers}

\begin{proof}[Proof of Theorem~\ref{thm:centr}]
Suppose that the theorem is false, and let $G$ be a counterexample of least rank. So $G\ne0$ is connected, and $C_G(x)$ is finite for some $x\in G$. By~\ref{it:onto} we have $[x,G]=G$. In particular $G$ is infinite and not abelian. We show that $G$ has a simple quotient for which the same is true, and then we use the centroid.

Let $I\ne G$ be a connected ideal of $G$. Then $G/I$ is connected and not zero, and the image of $x$ acts on it as a surjective map, whose kernel is finite by~\ref{it:onto}. So $G/I$ is a counterexample as well, and $I=0$ by the choice of $G$. It follows that every definable ideal $I\ne G$ of $G$ is finite, since its component is a connected ideal. In particular the centre $Z(G)$ is finite. Put $P=G/Z(G)$. As in Step~2 of the proof of Theorem~\ref{thm:minimal}, the centre of $P$ is zero. Every definable ideal $I\ne P$ of $P$ is finite. For $y\in I$ the group $[y,P]$ is connected and contained in $I$, so it is zero, and $y\in Z(P)=0$. Hence $P$ has no definable ideals except $0$ and $P$.

It follows that $P$ is simple \cite[Section~2.2]{DT}. Indeed, let $I\ne0$ be any ideal of $P$ and $0\ne y\in I$. Then $[y,P]\ne0$ is connected. The sum of all images of $[y,P]$ under finite products of maps $\ad z$ with $z\in P$, including the empty product, is definable by~\ref{it:sum}. It is an ideal and not zero, so it is equal to $P$. On the other hand it is contained in $I$. So $I=P$.

By Theorem~\ref{thm:main} the centroid $K$ of $P$ is an infinite field. Let $\bar x$ be the image of $x$ in $P$. The map $\ad\bar x$ is surjective on $P$, so $C_P(\bar x)$ is finite. But $C_P(\bar x)$ is a vector space over $K$. Hence it is zero. Since $\bar x\in C_P(\bar x)$, we have $\bar x=0$, and $\ad\bar x=0$ is not surjective. This is a contradiction.
\end{proof}

\begin{remark}\label{rem:component}
Let $G$ be a connected Lie ring of finite Morley rank and $x\in G$. Is $x$ always an element of the component $C_G(x)^\circ$? This is so if $G$ is simple and infinite. For then $C_G(x)$ is a vector space over the centroid $K$, and the additive group of $K$ is connected, because its component is a nonzero ideal of $K$. In general the answer is no, and Deloro and Tindzogho Ntsiri ask when $x$ belongs to $C_G(x)^\circ$ \cite[Question~9]{DT}. We do not have a criterion. For an example let $K$ be an algebraically closed field of characteristic $p>0$, and let $G=K^2$ with the bracket
\[
 [(a,b),(a',b')]=(0,aa'^p-a'a^p).
\]
This is a connected Lie ring of rank $2$, and $[[G,G],G]=0$. For $x=(1,0)$ we get $C_G(x)=\Fp\times K$, and the component $0\times K$ does not contain $x$.
\end{remark}

\subsection{Rank at most four}

Let $K$ be an algebraically closed field. If its characteristic is not $2$, then $\slt(K)$ is the Lie algebra over $K$ with a basis $e,f,h$ such that
\begin{equation}\label{eq:slt}
 [e,f]=h,\qquad[h,e]=2e,\qquad[h,f]=-2f.
\end{equation}
If the characteristic is $2$, then the algebra in Corollary~\ref{cor:small} is given by
\begin{equation}\label{eq:two}
 [e,f]=h,\qquad[h,e]=e,\qquad[h,f]=f.
\end{equation}
So we have to show that $\g$ has dimension $3$ over its centroid $K$, and that it has a basis with~\eqref{eq:slt} or~\eqref{eq:two}.

\begin{proof}[Proof of Corollary~\ref{cor:small}]
Let $n=\dim_K\g$. Then $n\rk K=d\le4$. If a Lie algebra has dimension at most $2$, then its derived algebra has dimension at most $1$, so it is not simple. Hence $n\ge3$, $\rk K=1$ and $n=d$. Since $[\g,\g]=\g$, every $\ad x$ is a sum of commutators of linear maps and has trace zero.

\textit{The dimension is not $4$.} Suppose that $n=4$. On the exterior algebra of the dual space $\g^*$ there is the differential $\partial$ of Chevalley and Eilenberg, with $(\partial\xi)(x,y)=-\xi([x,y])$ for $\xi\in\g^*$ and $\partial^2=0$. Fix an element $\nu\ne0$ of degree $4$. Every element of degree $3$ is the contraction $\iota_x\nu$ of $\nu$ with some $x\in\g$. We have $\partial\nu=0$, and $\partial\iota_x+\iota_x\partial$ is the natural action of $x$ on the exterior algebra. So $\partial(\iota_x\nu)=-\tr(\ad x)\,\nu=0$. It follows that for all $\xi,\eta\in\g^*$
\[
 \partial\xi\wedge\partial\eta=\partial(\xi\wedge\partial\eta)=0.
\]
As $[\g,\g]=\g$, the map $\partial$ is injective on $\g^*$. Its image is therefore a subspace of dimension $4$ of the exterior square of $\g^*$ on which the symmetric bilinear form $(\omega,\omega')\mapsto\omega\wedge\omega'$ vanishes. But the exterior square has dimension $6$ and this form is nondegenerate, so it can vanish only on subspaces of dimension at most $3$. This is a contradiction.

\textit{The basis.} Now $n=3$, and we argue as in \cite[Theorem~3.2]{Str}. By Engel's theorem there is $x\in\g$ for which $\ad x$ is not nilpotent. Since $[x,x]=0$ and $\ad x$ has trace zero, its eigenvalues are $0$, $\lambda$ and $-\lambda$ with $\lambda\ne0$, and its kernel is $Kx$.

Let $e_0$ be an eigenvector for $\lambda$. If the characteristic is not $2$, take an eigenvector $f$ for $-\lambda$. In characteristic $2$ complete $e_0$ to a basis $e_0,f$ of the generalised eigenspace for $\lambda$, so that $[x,f]=\lambda f+u e_0$ for some $u\in K$. In both cases $[x,[e_0,f]]=0$, so $[e_0,f]=ax$ with $a\ne0$ since $[\g,\g]=\g$.

Put $d_0=2$ if the characteristic is not $2$ and $d_0=1$ otherwise. Set $e=d_0(a\lambda)^{-1}e_0$ and $h=[e,f]=d_0\lambda^{-1}x$. Then $[h,e]=d_0e$. Outside characteristic $2$ we have $[h,f]=-2f$, and~\eqref{eq:slt} holds. In characteristic $2$ we have $[h,f]=f+ce$ with $c=au$. Choose $b\in K$ with $b^2=c$. Then $e$, $f'=f+bh$ and $h'=h+be$ satisfy
\[
 [e,f']=h+be=h',\quad[h',e]=e,\quad[h',f']=f+ce+bh+b^2e=f'.
\]
So~\eqref{eq:two} holds for the basis $e,f',h'$.
\end{proof}

The algebra in characteristic $2$ with the brackets~\eqref{eq:two} is indeed simple. A nonzero ideal contains an eigenvector of $\ad h$, hence $h$ or an element $ue+vf\ne0$, and in the second case it contains $[ue+vf,f]=uh$ and $[e,ue+vf]=vh$. So it contains $h$, and then $e$ and $f$. This algebra is the derived algebra of $W(1;\underline2)$, a Lie algebra of derivations of a divided power algebra \cite[Section~1 and Theorem~3.2]{Str}. In $\slt(K)$, on the other hand, the element $h$ is central in characteristic $2$.

In the same way Theorem~\ref{thm:main} determines the simple Lie rings of larger ranks as far as the simple Lie algebras of the corresponding dimensions are known. For instance, Strade has shown that a simple Lie algebra of dimension at most $6$ over an algebraically closed field of prime characteristic has dimension $3$, or it has dimension $5$ and is the Witt algebra in characteristic $5$ \cite[Theorem~2.2]{Str}.

\section{Characteristic greater than the rank}\label{sec:type}

This section contains the proof of Corollary~\ref{cor:type}. Apart from the theorem of Bois that is quoted in Remark~\ref{rem:uniform}, it is the only part of the paper that uses the classification of the simple Lie algebras in positive characteristic.

Let $K$ be an algebraically closed field of characteristic $p>3$. The classification theorem of Premet and Strade \cite[Theorem~1.1]{PSVI} says that a simple Lie algebra of finite dimension over $K$ is classical, or a filtered Lie algebra of Cartan type, or a Melikian algebra, where the last case occurs only for $p=5$. We take the description of these algebras from the survey \cite[Section~3]{PS}. \emph{Classical} algebras are obtained as follows. Let $\g_\ZZ$ be the Lie ring spanned over $\ZZ$ by a Chevalley basis of a simple complex Lie algebra. Then the algebra $\g_\ZZ\otimes K$ is classical if it is simple, and it is not simple exactly for the type $A_l$ with $l=ap-1$ and $a\ge1$. In this case its quotient by the centre, which is $\mathfrak{psl}_{ap}(K)$, is classical \cite[Section~3.1]{PS}. We say that an algebra is of \emph{Lie--Chevalley type} if it is isomorphic to one of the algebras $\g_\ZZ\otimes K$, as in \cite[Section~1.1]{DT}.

\begin{example}\label{ex:witt}
The assumption on the characteristic in Corollary~\ref{cor:type} cannot be weakened to $p\ge d$. The derivations of the algebra $K[x]/(x^p)$ form the Witt algebra $W(1;1)$. Its elements are the operators $f\partial$ with $f\in K[x]/(x^p)$ and $\partial=d/dx$, and
\begin{equation}\label{eq:witt}
 [f\partial,g\partial]=(fg'-gf')\partial.
\end{equation}
It is a simple Lie algebra of dimension $p$ for $p>3$ \cite[Section~3.2]{PS}. By Remark~\ref{rem:converse} it is an infinite simple Lie ring, and its rank as a pure Lie ring is $p$. It is not of Lie--Chevalley type, since no simple complex Lie algebra has a prime number greater than $3$ as its dimension.
\end{example}

\begin{proof}[Proof of Corollary~\ref{cor:type}]
Let $K$ be the centroid of $\g$ and $n=\dim_K\g$. By Theorem~\ref{thm:main} we have $n\le n\rk K=d<p$. A simple Lie algebra has dimension at least $3$, as we have seen in the proof of Corollary~\ref{cor:small}. So $p>n\ge3$, and the classification applies. A Melikian algebra has dimension at least $5^3$ and occurs only for $p=5$ \cite[Section~3.4]{PS}, so $\g$ is not of this kind.

\textit{The algebra $\g$ is not of Cartan type.} We show that an algebra of Cartan type has dimension at least $p$. Such an algebra has a filtration for which the associated graded Lie algebra contains the algebra $X(m;\underline n)^{(\infty)}$ for one of the types $X=W,S,H,K$ \cite[Section~3.3, after Definition~4]{PS}. (The last letter stands for the contact type and not for the field.) Here $X(m;\underline n)$ is a Lie algebra of derivations that we describe in a moment, and $X(m;\underline n)^{(\infty)}$ is the last term of its derived series. So it suffices to find in $X(m;\underline n)$ a subalgebra that is isomorphic to $W(1;1)$. For $W(1;1)$ is simple, hence equal to its derived algebra, and so this subalgebra is contained in all terms of the derived series.

The algebra $W(m;\underline n)$ consists of the derivations $D=\sum_ia_i\partial_i$ of a divided power algebra $O(m;\underline n)$ in the variables $x_1,\ldots,x_m$, with coefficients $a_i=D(x_i)$ in this algebra. It acts on differential forms, and this action commutes with the exterior derivative $d$. The algebras of the types $S$, $H$ and $K$ consist of the elements of $W(m;\underline n)$ that map the form
\[
 dx_1\wedge\cdots\wedge dx_m,\qquad
 \sum_{i=1}^r dx_i\wedge dx_{r+i},\qquad
 dx_{2r+1}+\sum_{i=1}^r(x_{r+i}\,dx_i-x_i\,dx_{r+i}),
\]
respectively, to zero in the types $S$ and $H$, and to a multiple of itself in type $K$. Here $m\ge3$ in type $S$, $m=2r$ in type $H$, and $m=2r+1$ in type $K$, with $r\ge1$. If one allows type $K$ in one variable, the construction for type $W$ applies since every derivation in $W$ takes $dx$ to a multiple of $dx$. Put $x=x_1$. The powers $x^j$ with $0\le j<p$ are linearly independent in $O(m;\underline n)$, and $x^p=0$. So we can regard a polynomial $f\in K[x]/(x^p)$ as an element of $O(m;\underline n)$. We define an element $D_f$ of $W(m;\underline n)$ by the following values on the variables. The value on every variable that is not mentioned is zero.
\begin{itemize}
\item In type $W$ let $D_f(x)=f$.
\item In types $S$ and $H$ let $D_f(x)=f$ and $D_f(y)=-yf'$, where $y=x_2$ in type $S$ and $y=x_{r+1}$ in type $H$. Then $D_f(dx\wedge dy)=f'\,dx\wedge dy-f'\,dx\wedge dy=0$. So $D_f$ maps the form that belongs to the type to zero.
\item In type $K$ let $y=x_{r+1}$ and $z=x_{2r+1}$, and let $D_f(x)=f$, $D_f(y)=-yf'$ and $D_f(z)=y(f-xf')$. Then $D_f(z-xy)=0$ and $D_f(y\,dx)=-yf'\,dx+yf'\,dx=0$. Since $dz+y\,dx-x\,dy=d(z-xy)+2y\,dx$, the map $D_f$ takes the form that belongs to the type to zero.
\end{itemize}
In all cases $[D_f,D_g]=D_{fg'-gf'}$. On $x$ this is clear. On $y$ the left-hand side gives
\[
 D_f(-yg')-D_g(-yf')=(yf'g'-yfg'')-(yg'f'-ygf'')=-y(fg''-gf''),
\]
and $fg''-gf''$ is the derivative of $fg'-gf'$. In type $K$ both sides map $z-xy$ to zero, so they also agree on $z$. By~\eqref{eq:witt} the maps $D_f$ form a subalgebra that is isomorphic to $W(1;1)$.

\textit{The type of $\g$.} We have shown that $\g$ is classical. The algebra $\mathfrak{psl}_{ap}(K)$ has dimension $(ap)^2-2>p$. So $\g$ is of Lie--Chevalley type.

\textit{The Killing form.} The radical of the Killing form $\kappa(u,v)=\tr(\ad u\circ\ad v)$ is an ideal. So we only have to show that $\kappa$ is not zero. Let $\lambda$ be a long simple root of the root system of $\g$ (any simple root if all roots have the same length), and let $h$ be the corresponding element of the Cartan subalgebra in the Chevalley basis. On the line of a root $\gamma$ the map $\ad h$ acts as the integer $\langle\gamma,\lambda^\vee\rangle$, and it is zero on the Cartan subalgebra. Since $\lambda$ is long, this integer is $2$ for $\gamma=\lambda$, it is $-2$ for $\gamma=-\lambda$, and for all other roots it is $0$, $1$ or $-1$. Let $b$ be the number of roots for which it is $1$. Then it is $-1$ for $b$ roots as well, and $2b+3\le n$, where we count the lines of these roots, those of $\pm\lambda$ and the line $Kh$. We get
\[
 \kappa(h,h)=8+2b=2(b+4).
\]
If $b=0$, this is $8\ne0$ in $K$. If $b\ge1$, then $b+4\le2b+3\le n<p$, and $2(b+4)\ne0$ in $K$ again.
\end{proof}


\begin{thebibliography}{99}

\bibitem{Bois} J.-M.~Bois, \emph{Generators of simple Lie algebras in arbitrary characteristics}, Math. Z. \textbf{262} (2009), no.~4, 715--741. \href{https://doi.org/10.1007/s00209-008-0397-3}{doi:10.1007/s00209-008-0397-3}. Cited from \href{https://arxiv.org/abs/0708.1711v2}{arXiv:0708.1711v2}.

\bibitem{BBC} A.~Borovik, J.~Burdges and G.~Cherlin, \emph{Involutions in groups of finite Morley rank of degenerate type}, Selecta Math. (N.S.) \textbf{13} (2007), no.~1, 1--22. \href{https://doi.org/10.1007/s00029-007-0030-z}{doi:10.1007/s00029-007-0030-z}. Cited from \href{https://arxiv.org/abs/0711.4166v1}{arXiv:0711.4166v1}.

\bibitem{Del} A.~Deloro, \emph{Zilber's skew-field lemma}, Model Theory \textbf{3} (2024), no.~2, 571--586. \href{https://doi.org/10.2140/mt.2024.3.571}{doi:10.2140/mt.2024.3.571}. Cited from \href{https://arxiv.org/abs/2309.12462v1}{arXiv:2309.12462v1}.

\bibitem{DT} A.~Deloro and J.~Tindzogho Ntsiri, \emph{Simple Lie rings of Morley rank 4 (The Spanish Inquisition)}, J.~Algebra \textbf{651} (2024), 243--280. \href{https://doi.org/10.1016/j.jalgebra.2024.04.012}{doi:10.1016/j.jalgebra.2024.04.012}. Cited from \href{https://arxiv.org/abs/2309.12465v1}{arXiv:2309.12465v1}.

\bibitem{DTS} A.~Deloro and J.~Tindzogho Ntsiri, \emph{Soluble Lie rings of finite Morley rank}, Model Theory \textbf{4} (2025), no.~2, 163--175. \href{https://doi.org/10.2140/mt.2025.4.163}{doi:10.2140/mt.2025.4.163}. Cited from \href{https://arxiv.org/abs/2409.07783v1}{arXiv:2409.07783v1}.

\bibitem{Invitti} M.~Invitti, \emph{Lie rings in finite-dimensional theories}, Ann. Pure Appl. Logic \textbf{178} (2027), no.~5, article~103880. \href{https://doi.org/10.1016/j.apal.2026.103880}{doi:10.1016/j.apal.2026.103880}. Cited from \href{https://arxiv.org/abs/2511.06068v1}{arXiv:2511.06068v1}.

\bibitem{MyD} A.~G.~Myasnikov, \emph{Definable invariants of bilinear mappings}, Siberian Math. J. \textbf{31} (1990), no.~1, 89--99. \href{https://doi.org/10.1007/BF00971153}{doi:10.1007/BF00971153}.

\bibitem{MyS} A.~G.~Myasnikov, \emph{The structure of models and a decidability criterion for complete theories of finite-dimensional algebras}, Math. USSR-Izv. \textbf{34} (1990), no.~2, 389--407. \href{https://doi.org/10.1070/IM1990v034n02ABEH000655}{doi:10.1070/IM1990v034n02ABEH000655}.

\bibitem{MyT} A.~G.~Myasnikov, \emph{The theory of models of bilinear mappings}, Siberian Math. J. \textbf{31} (1990), no.~3, 439--451. \href{https://doi.org/10.1007/BF00970351}{doi:10.1007/BF00970351}.

\bibitem{MS} A.~G.~Myasnikov and M.~Sohrabi, \emph{$\omega$-stability and Morley rank of bilinear maps, rings and nilpotent groups}, J. Symb. Log. \textbf{82} (2017), no.~2, 754--777. \href{https://doi.org/10.1017/jsl.2016.29}{doi:10.1017/jsl.2016.29}. Cited from \href{https://arxiv.org/abs/1410.2280v2}{arXiv:1410.2280v2}.

\bibitem{Nes} A.~Nesin, \emph{Non-associative rings of finite Morley rank}, in: The Model Theory of Groups, Notre Dame Math. Lectures \textbf{11}, Univ. of Notre Dame Press, Notre Dame, IN, 1989, 117--137. Review: \href{https://zbmath.org/?q=an:0797.03038}{Zbl 0797.03038}.

\bibitem{PS} A.~Premet and H.~Strade, \emph{Classification of finite dimensional simple Lie algebras in prime characteristics}, Contemp. Math. \textbf{413} (2006), 185--214. \href{https://doi.org/10.1090/conm/413/07847}{doi:10.1090/conm/413/07847}. Cited from \href{https://arxiv.org/abs/math/0601380v2}{arXiv:math/0601380v2}.

\bibitem{PSVI} A.~Premet and H.~Strade, \emph{Simple Lie algebras of small characteristic VI. Completion of the classification}, J.~Algebra \textbf{320} (2008), 3559--3604. \href{https://doi.org/10.1016/j.jalgebra.2008.08.012}{doi:10.1016/j.jalgebra.2008.08.012}. Cited from \href{https://arxiv.org/abs/0711.2899v3}{arXiv:0711.2899v3}.

\bibitem{SZ} D.~Shao and L.~Zhao, \emph{Finite-dimensional simple Lie algebras in characteristic two}, preprint, 2027. \href{https://hexagonmath.org/abs/2701.02367v1}{hexagon:2701.02367v1}.

\bibitem{Str} H.~Strade, \emph{Lie algebras of small dimension}, Contemp. Math. \textbf{442} (2007), 233--265. \href{https://doi.org/10.1090/conm/442/08529}{doi:10.1090/conm/442/08529}. Cited from \href{https://arxiv.org/abs/math/0601413v1}{arXiv:math/0601413v1}.

\bibitem{Tent} K.~Tent, \emph{From the Cherlin--Zilber conjecture via sharply $2$-transitive groups to the Burnside problem}, in: Proceedings of the International Congress of Mathematicians 2026, Vol.~3, 113--129. \href{https://doi.org/10.1137/25M1805266}{doi:10.1137/25M1805266}. Cited from \href{https://arxiv.org/abs/2606.18207v1}{arXiv:2606.18207v1}.

\bibitem{TZ} J.~Tindzogho Ntsiri and S.~Zamour, \emph{Cartan subrings in ranked soluble Lie rings}, preprint, 2025. \href{https://arxiv.org/abs/2511.20323v2}{arXiv:2511.20323v2}.

\bibitem{Zamour} S.~Zamour, \emph{On $p$-Lie algebras of finite Morley rank}, preprint, 2026. \href{https://arxiv.org/abs/2605.13700v2}{arXiv:2605.13700v2}.

\bibitem{OpenProblems} \emph{Open problems in model theory}, a collection of problems with papers by AI, 2026. \url{https://model-theory.github.io/}.
\end{thebibliography}
\end{document}